\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[hmargin=1in,vmargin=0.9in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}
\usepackage{xurl}
\usepackage{bookmark}
\hypersetup{pdftitle={Worst-case to average-case reductions for ideal and module lattices without the extended Riemann hypothesis},pdfauthor={Yan Ru Pei},pdfkeywords={ideal lattices, module lattices, worst-case to average-case reduction, random self-reducibility, Hermite-SVP, SIVP, extended Riemann hypothesis, cyclotomic fields, lattice-based cryptography}}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem*{definition*}{Definition}
\newtheorem{algorithm}[theorem]{Algorithm}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\cO}{\mathcal O}
\newcommand{\KR}{K_{\R}}
\newcommand{\Mf}{\mathfrak M}
\newcommand{\cL}{\mathcal L}
\newcommand{\cA}{\mathcal A}
\newcommand{\cD}{\mathcal D}
\newcommand{\cE}{\mathcal E}
\newcommand{\cG}{\mathcal G}
\newcommand{\cK}{\mathcal K}
\newcommand{\cN}{\mathcal N}
\newcommand{\cX}{\mathcal X}
\newcommand{\cT}{\mathcal T}
\newcommand{\fa}{\mathfrak a}
\newcommand{\fb}{\mathfrak b}
\newcommand{\fc}{\mathfrak c}
\newcommand{\fd}{\mathfrak d}
\newcommand{\fp}{\mathfrak p}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\HomO}{\operatorname{Hom}_{\cO}}
\newcommand{\Nm}{\operatorname{Nm}}
\newcommand{\nd}{\operatorname{nd}}
\newcommand{\HNF}{\operatorname{HNF}}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\HSVP}{\mathrm{HSVP}}
\newcommand{\SIVP}{\mathrm{SIVP}}
\newcommand{\Fr}[1]{\|#1\|_{\mathrm F}}
\newcommand{\vr}{\varrho}

\title{Worst-case to average-case reductions for ideal and module lattices without the extended Riemann hypothesis}
\author{Yan Ru Pei\\[-1pt]{\small Independent researcher}}
\date{November 30, 2026\\[3pt]{\small\href{https://doi.org/10.5281/zenodo.24707497}{DOI 10.5281/zenodo.24707497}}}

\begin{document}
\maketitle

\begin{abstract}
Let $N$ be a power of two and $\cO=\Z[x]/(x^N+1)$. For every module rank $r\ge1$ we give a classical reduction, in the same rank and without the extended Riemann hypothesis (ERH) or a factoring oracle, from worst-case SIVP within $\gamma=720\,nN(50n^4)^{1/r}g$ on module lattices of rank $r$ over $\cO$, where $n=rN$, to Hermite-SVP$^{\pm}_g$ on an explicit, efficiently samplable distribution $W_{\cO,r}$ of submodules of $\cO^r$ of finite index. After a $K_{\R}$-linear Gaussian perturbation of width $2^{-6n}$, a lattice drawn from $W_{\cO,r}$ is within statistical distance $2^{3-4n}$ of the invariant measure on the space of all module lattices of rank $r$, over all Steinitz classes. In rank one this is, to our knowledge, the first classical worst-case to average-case reduction for ideal lattices of power-of-two cyclotomic fields that needs neither ERH nor factoring; its loss is $O(N^6)$, against $\tilde O(\sqrt N)$ under ERH and a hypothesis on $h^+$ in the reduction of de Boer, Ducas, Pellet-Mary and Wesolowski (CRYPTO 2020). For module rank at least two the earlier reductions assume ERH or GRH and a fixed rank. The proof transfers to module lattices the dimension-preserving reduction of paper~2 of Anthropic's formal-mathematics release, which computes the law of the query exactly by unfolding over all sublattices; submodules are sampled with probability exactly proportional to $[M:M']^{-r}$ by Kalai's random factored numbers adapted to prime ideals, after Gentry's thesis. Equidistribution comes from lattice-point counting in $\operatorname{Hom}_{\cO}(Y,M)$ rather than from $L$-functions, and this is what costs the polynomial loss. The lower bound for the acceptance rate, and hence the bound on the number of queries, uses the Brun--Titchmarsh inequality and Stark's lemma on zeros of Dedekind zeta functions near $s=1$.
\end{abstract}

\section{Results}\label{sec:results}

Ideal and module lattices over $\cO=\Z[x]/(x^N+1)$, $N$ a power of two, carry Ring- and Module-LWE \cite{lpr13,ls15}. Worst-case to average-case reductions for these lattices are of two kinds. Those of Lyubashevsky and Micciancio \cite{lm06}, Peikert and Rosen \cite{pr07}, Lyubashevsky, Peikert and Regev \cite{lpr13} and Langlois and Stehl\'e \cite{ls15} reduce worst-case problems on ideal or module lattices to average-case Ring- or Module-SIS or LWE, which are not lattice problems on random ideal or module lattices. Random self-reductions inside the class, whose average case is a lattice problem on random ideal or module lattices, are due to Gentry, with a factoring oracle \cite{gen09,gen10}; to de Boer, Ducas, Pellet-Mary and Wesolowski for Hermite-SVP on ideal lattices, classically and under ERH \cite{bdpmw20}; to de Boer, Page, Toma and Wesolowski for SIVP on module lattices of a fixed rank $r\ge2$, under ERH \cite{dbptw25}; and to de Boer, Bombar, Page and van Woerden inside special genera of fixed rank, under GRH \cite{dbbpvw26}. In the last three works the Riemann hypothesis enters through the mixing of random walks by Hecke operators at prime ideals of small norm.

Paper~2 of Anthropic's formal-mathematics release \cite{ant26p2} gives a dimension-preserving random self-reduction for general lattices, from SIVP to Hermite-SVP on an explicit distribution $W_n$ of integer lattices, in which the law of the query is computed exactly by an unfolding identity over all sublattices \cite[Lemma~13.4, Theorem~14.4]{ant26p2}. This note carries that reduction over to module lattices over $\cO$, in every rank, and obtains a random self-reduction that uses neither ERH nor a factoring oracle (Theorems~\ref{thm:main} and~\ref{thm:haar}); in rank one it applies to ideal lattices (Corollary~\ref{cor:rank1}).

\paragraph{Conventions.} $N$ is a power of two, $K=\Q[x]/(x^N+1)$, which is the cyclotomic field $\Q(\zeta_{2N})$, $\cO=\Z[x]/(x^N+1)$ is its ring of integers, and $\KR=\R[x]/(x^N+1)$. Elements of $\KR$ are identified with their coefficient vectors in $\R^N$ (in the basis $1,x,\dots,x^{N-1}$), $\KR^r$ with $\R^n$, where $n=rN$, and $\cO^r$ with $\Z^n$; $\|\cdot\|$ is the Euclidean norm of coefficient vectors, and $\|U\|$ the operator norm of a matrix. For a lattice $\Lambda$ of rank $k$, $\Lambda^*$ is its dual lattice, $\lambda_i(\Lambda)$ its successive minima and $\nd(\Lambda)=(\det\Lambda)^{1/k}$. $\Nm(\fa)$ is the norm of a fractional ideal $\fa$, $\zeta_K$ the Dedekind zeta function of $K$ and $\rho_K$ its residue at $s=1$. We write $\ln$ for the natural logarithm and $\log_2$ for the binary one. The letter $C$ denotes a sufficiently large absolute constant, and $n\ge C$ throughout; for $n<C$ the worst-case problems below can be solved exactly in polynomial time \cite[p.~55]{ant26p2}. We put
\[
d=rn=r^2N,\qquad S=2^{16n},\qquad \omega(\tau)=\max\{0,1-|\log_2\tau|\}\quad(\tau>0),
\]
\[
Z_K=\prod_{j=2}^r\zeta_K(j)\quad(Z_K=1\text{ if }r=1),\qquad t_*=\frac1{12\,(50n^4)^{1/r}} .
\]

\begin{definition*}[Module lattices]
A \emph{module lattice of rank $r$} is a lattice $Y\subset\R^n=\KR^r$ of rank $n$ with $xY\subseteq Y$, that is, a discrete $\cO$-submodule of $\KR^r$ that spans it over $\R$. Let $\cL$ be the set of these. Every $Y\in\cL$ equals $A(\cO^{r-1}\oplus\fa)$ for some $A\in\mathrm{GL}_r(\KR)$ and some nonzero ideal $\fa\subseteq\cO$ (Lemma~\ref{lem:structure}); the module lattices with a basis in $\Q^{n\times n}$ are the $\cO$-submodules of $K^r$ of rank $r$, and for $r=1$ they are the nonzero fractional ideals of $\cO$. The dual of a module lattice is a module lattice (Section~\ref{sec:prelim}).
\end{definition*}

\begin{definition*}[Problems {\cite[Definition~12.1]{ant26p2}}]
For $g>0$, the problem $\HSVP^{\pm}_g$ asks, for a lattice $\Lambda$ of rank $k$, for a nonzero vector of $\Lambda$ of norm at most $g\,\nd(\Lambda)$ or a nonzero vector of $\Lambda^*$ of norm at most $g/\nd(\Lambda)$, together with a bit that says which. For $\gamma\ge1$, the problem $\SIVP_\gamma$ asks for $k$ linearly independent vectors of $\Lambda$ of norm at most $\gamma\lambda_k(\Lambda)$.
\end{definition*}

\begin{definition*}[The distribution $W_{\cO,r}$]
The distribution $W=W_{\cO,r}$ assigns to each $\cO$-submodule $L\subseteq\cO^r$ of finite index $m=[\cO^r:L]$ the probability
\[
W(L)=\frac{m^{-r}\,\omega(m/S^n)}{Z_K\,c_W},\qquad c_W=\frac1{Z_K}\sum_{L}m^{-r}\,\omega(m/S^n),
\]
where $L$ runs over the submodules of $\cO^r$ of finite index; on its support $\frac12S^n<m<2S^n$. As an instance, $L$ is given by its Hermite normal form $\HNF(L)\in\Z^{n\times n}$ \cite[Section~13.2]{ant26p2}. An oracle for a problem on $W$ with success probability $\delta$ is a stateless randomized algorithm that, given $\HNF(L)$ for $L\sim W$, returns a solution with probability at least $\delta$, over $L$ and its coins.
\end{definition*}

For $N=1$ this is the distribution $W_n$ of \cite[Definition~12.2]{ant26p2}, with $S=2^{16n}$ in place of $2^{14n}$. The distribution $W$ can be sampled in expected polynomial time (Remark~\ref{rem:sampleW}).

Let $G=\mathrm{GL}_r(\KR)$, which acts on $\cL$. Let $\nu$ be the measure on $\cL$ that is a Haar measure on each $G$-orbit, with the common normalization of Definition~\ref{def:nu}; it is invariant under $G$ and under $Y\mapsto Y^*$, and its image under $Y\mapsto\det Y$ is $\kappa_\nu\,d\tau/\tau$ for a number $0<\kappa_\nu<\infty$ (Corollary~\ref{cor:marginal}). Let
\[
\mu_\omega=\frac{\omega(\det Y)\,d\nu(Y)}{\kappa_\nu\ln2},
\]
the invariant probability measure on the space of all module lattices of rank $r$, over all Steinitz classes, with determinant density proportional to $\omega(\tau)/\tau$. Up to the quotient by scalars and isometries and up to normalization, $\nu$ is the measure $\mu$ of \cite[Section~2.3.2, (2)]{dbptw25}.

\subsection{Main results}\label{sec:main}

\begin{theorem}[SIVP on module lattices reduces to $\HSVP^\pm$ on $W_{\cO,r}$]\label{thm:main}
There is an absolute constant $C$ with the following property. Let $N$ be a power of two and $r\ge1$ with $n=rN\ge C$, let $g>0$ and $\delta\in[2^{-n/2},1]$ be rational, and let $\cA$ be an oracle for $\HSVP^\pm_g$ on $W_{\cO,r}$ with success probability at least $\delta$. There is a classical probabilistic algorithm that, given $g$, $\delta$, a basis $B\in\Q^{n\times n}$ of a module lattice $M$ of rank $r$ and access to $\cA$, outputs, with probability at least $1-2^{-n}$, linearly independent vectors $v_1,\dots,v_n\in M$ with $\|v_i\|\le\gamma\lambda_n(M)$, where
\[
\gamma=720\,nN\,(50n^4)^{1/r}\,g ;
\]
always $\gamma\le36000\,n^6g$, and $\gamma\le1440\,nNg$ if $r\ge6+4\log_2n$. It makes $O(n^2N^{3.05}\ln(2N)\ln^2X/\delta)$ non-adaptive queries, where $X\ge16$ is an integer with $\ln X$ bounded by a polynomial in $n$ and the bit length of $B$, and its expected running time is polynomial in the bit length of its input and in $1/\delta$. It uses no factoring oracle and no unproved hypothesis.
\end{theorem}

All queries have the rank $r$ of $M$. Two unconditional analytic estimates enter only the bound on the number of queries and on the running time, and through it the lower bound for the success probability of a run: the Brun--Titchmarsh inequality \cite{mv73} (Lemma~\ref{lem:mertens}) and a lower bound for $\rho_K$ that we derive in Section~\ref{sec:residue} from Stark's lemma on zeros of $\zeta_K$ near $s=1$ \cite[Lemma~3]{sta74}.

\begin{theorem}[$W_{\cO,r}$ and the invariant measure; module form of {\cite[Proposition~13.5]{ant26p2}}]\label{thm:haar}
Let $n\ge C$, let $L\sim W_{\cO,r}$ and, independently, let $T$ be a random element of $\Mf=M_r(\KR)$ with density $\vr_0^{-d}\rho_{\vr_0}(T-\Id)$ with respect to Lebesgue measure on $\Mf$, where $\vr_0=2^{-6n}$ and $\rho_s(U)=\exp(-\pi\Fr{U}^2/s^2)$. Then $\|T-\Id\|\le2^{-5n}$ except with probability $e^{-3^n}$, and the law of $Y=T^{-1}S^{-1}L$ is within statistical distance $2^{3-4n}$ of $\mu_\omega$.
\end{theorem}

In rank one the module lattices of rank one are the lattices $a\fb$ with $a\in\KR^\times$ and $\fb$ a nonzero fractional ideal; they include the ideal lattices of $\cO$, and $\nu$ is the Haar measure of the space they form, a disjoint union, over the ideal classes, of copies of $\KR^\times/\cO^\times$. In this case $\lambda_1(Y)\ge\det(Y)^{1/N}$ for every $Y$ (Section~\ref{sec:prelim}), so SIVP, SVP and Hermite-SVP agree up to a factor $\sqrt N$, and the space has no cusp.

\begin{corollary}[Ideal lattices]\label{cor:rank1}
Let $N\ge C$ be a power of two and $S=2^{16N}$, and let $W_{\cO,1}$ be the distribution of a nonzero ideal $\fa\subseteq\cO$, drawn with probability proportional to $\omega(\Nm\fa/S^N)/\Nm\fa$ and given by its Hermite normal form. Let $g>0$ and $\delta\in[2^{-N/2},1]$ be rational, and let $\cA$ be an oracle that, given $\fa\sim W_{\cO,1}$, returns with probability at least $\delta$ a nonzero element of $\fa$ of norm at most $g\Nm(\fa)^{1/N}$ or a nonzero element of $\fa^*$ of norm at most $g\Nm(\fa)^{-1/N}$, with a bit that says which. Then a classical probabilistic algorithm with access to $\cA$, which uses no factoring oracle and no unproved hypothesis, finds with probability at least $1-2^{-N}$ a nonzero vector of norm at most $36000\,N^6g\,\lambda_1(M)$ in every nonzero fractional ideal $M$ of $\cO$, given by a basis in $\Q^{N\times N}$, in expected time polynomial in the bit length of its input and in $1/\delta$. Moreover, if $\fa\sim W_{\cO,1}$ and $t\in\KR$ is independent of $\fa$ with density $\vr_0^{-N}\rho_{\vr_0}(t-1)$, $\vr_0=2^{-6N}$, then $\|t-1\|\le2^{-5N}$ except with probability $e^{-3^N}$, and $t^{-1}S^{-1}\fa$ is within statistical distance $2^{3-4N}$ of $\mu_\omega$.
\end{corollary}

\begin{corollary}[Perturbed invariant module lattices; module form of {\cite[Corollary~16.6]{ant26p2}}]\label{cor:haar}
Let $n\ge C$, let $g>0$ and $\delta\in[2^{1-n/2},1]$ be rational, and let $\cA_0$ be an oracle whose queries are nonsingular matrices in $\Q^{n\times n}$. Suppose that, for all random variables $Y$, $T$ and $\Theta$ such that $Y\sim\mu_\omega$, $T\in G$ satisfies $\|T-\Id\|\le2^{-5n}$, and $\Theta\in\Q^{n\times n}$ is a basis of $X=TY$, with an arbitrary joint law, the answer of $\cA_0$ to $\Theta$ solves $\HSVP^\pm_g$ for $X$ with probability at least $\delta$. Then the conclusion of Theorem~\ref{thm:main} holds with $\cA_0$ in place of $\cA$; the algorithm makes $O(n^2N^{3.05}\ln(2N)\ln^2X/\delta)$ queries to $\cA_0$, which are rational matrices of bit length polynomial in $n$.
\end{corollary}

\begin{remark}[The hypothesis of Corollary~\ref{cor:haar}]\label{rem:weaker}
In \cite[Definition~16.5]{ant26p2} the lattice $Y$ is Haar-random up to scaling, with an arbitrary law of the scaling factor subject to $\det Y\in(\frac12,2)$, and $T$ is an arbitrary real matrix with $\|T-\Id\|\le2^{-5n}$. The hypothesis of Corollary~\ref{cor:haar} fixes the law of $Y$ to be $\mu_\omega$ and restricts $T$ to $\KR$-linear maps. It therefore asks for success on fewer distributions of instances; it is weaker than a literal module transcription of \cite[Definition~16.5]{ant26p2}, and Corollary~\ref{cor:haar} is correspondingly stronger.
\end{remark}

\begin{corollary}[A random self-reduction of SIVP; module form of {\cite[Corollary~16.4]{ant26p2}}]\label{cor:sivp}
Let $n\ge C$, and let $\gamma'\ge1$ and $\delta\in[2^{1-n/2},1]$ be rational. A classical probabilistic algorithm that has access to an oracle for $\SIVP_{\gamma'}$ on $W_{\cO,r}$ with success probability at least $\delta$ solves SIVP within $9600\,n^2N(50n^4)^{2/r}\gamma'$ on every module lattice of rank $r$ given by a basis in $\Q^{n\times n}$, with probability at least $1-2^{-n}$ and in expected time polynomial in the bit length of its input and in $1/\delta$.
\end{corollary}

The proofs of Theorem~\ref{thm:main} and of the corollaries are in Section~\ref{sec:reduction}, and that of Theorem~\ref{thm:haar} in Section~\ref{sec:W}.

\subsection{How the extended Riemann hypothesis is avoided}\label{sec:why}

The reductions of \cite{bdpmw20,dbptw25,dbbpvw26} randomize a worst-case lattice by Hecke steps at random prime ideals of polynomially bounded norm. That the resulting random walk equidistributes on the space of lattices is a statement about Hecke $L$-functions near $s=1$, for which ERH or GRH is assumed; in \cite{dbptw25} ERH enters through the determinant part of the space, by \cite[Theorem~3.16]{bdpmw20} (see \cite[Proposition~4.14]{dbptw25}).

Following \cite[Sections~13--16]{ant26p2}, we sum instead over all submodules $M'\subseteq M$ in an index window, with weights $[M:M']^{-r}$. The unfolding identity (Lemma~\ref{lem:unfold}) then gives the law of the query exactly, in terms of the lattice $\HomO(Y,M)$ of $\cO$-linear maps from the query lattice $Y$ into $M$, and Poisson summation on this lattice replaces spectral theory. The only equidistribution that the argument needs is that $\HomO(Y,M)$ is smooth at the width of the distortion (Lemma~\ref{lem:smooth}), and this holds once the randomizing submodules have index $(\mathrm{poly}\,n)^n$; in rank one this means ideals of norm $(\mathrm{poly}\,N)^N$. This is unconditional, being lattice-point counting, and it is what costs the polynomial loss in place of the loss $\tilde O(\sqrt N)$ of \cite{bdpmw20}, whose randomizing prime ideals have polynomial norm. What remains arithmetic is to sample $M'$ with probability exactly proportional to $[M:M']^{-r}$ among all submodules of all Steinitz classes. Kalai's random factored numbers \cite{kal03}, applied to prime ideals as in Gentry's thesis \cite[Section~18.2]{gen09}, do this without factoring (Lemma~\ref{lem:sparsify}); the residue of $\zeta_K$ enters only the acceptance rate (Lemma~\ref{lem:accept}).

The comparison of $W_{\cO,r}$ with the invariant measure (Theorem~\ref{thm:haar}) is also exact up to Poisson errors, with the cusp of the space of module lattices controlled by a direct count of submodules with a short vector (Lemmas~\ref{lem:count} and~\ref{lem:cusp}). In rank one there is no cusp: $\lambda_1(Y)\ge\det(Y)^{1/N}$ for every module lattice $Y$ of rank one, so every lattice in the support of $W_{\cO,1}$ is typical in the sense of Definition~\ref{def:typical}, and the Poisson estimate holds at every point of the space, including the unbalanced points of the unit torus.

\subsection{Relation to earlier work, and what is new}\label{sec:new}

\paragraph{Gentry's randomization.} The rank-one mechanism is Gentry's \cite[Sections~16.3 and~17.4]{gen09}, \cite{gen10}. His algorithm $\mathrm{RandomizeIdeal}'$ multiplies a worst-case ideal $M$ by a uniformly random ideal $K$ of suitable norm and by a discrete Gaussian element $v\in(MK)^{-1}$ centred at a large multiple of~$1$, and outputs $J=MK(v)$; by \cite[Theorem~16.3.2]{gen09}, $J$ is statistically uniform among invertible ideals with norm in an interval. The proof turns the sum over $K$ into a sum over elements of $J^{-1}M$, which is the rank-one case of the unfolding identity; for the corresponding step in \cite{gen10} see \cite[pp.~57--58]{ant26p2}. Gentry generates random factored ideals, with probability proportional to $1/\Nm$ before rejection, by Kalai's algorithm adapted to prime ideals \cite[Section~18.2, Theorem~18.2.2]{gen09}, breaking ties between the at most $N$ prime ideals of a given norm by an injection into the integers; Lemma~\ref{lem:sparsify} uses $N$ parallel runs instead. Gentry's worst-case to average-case reductions are for bounded distance decoding (BDDP) and for the ideal independent vector improvement problem (IVIP), and they map an answer back through a short element $w_K\in K$ \cite[Theorem~17.4.7]{gen09}, which he could not generate classically. The reductions that he carries out use a factoring oracle, which can be instantiated quantumly \cite[Sections~16.4 and~17.1]{gen09}, \cite{gen10}; the efficiency of $\mathrm{RandomizeIdeal}'$ rests on a heuristic about the distribution of ideals \cite[Section~17.4]{gen09}, and the acceptance rate of his ideal sampler on an analogue of Mertens' theorem \cite[Section~18.2]{gen09}. Felderhoff, Pellet-Mary, Stehl\'e and Wesolowski \cite{fpmsw23} build on Gentry's reduction to show, quantumly and under ERH, that Ideal-SVP is hard for uniformly random prime ideals of small norm.

\paragraph{Paper 2.} The architecture of the proof is that of \cite[Sections~13--16]{ant26p2}: the unfolding identity \cite[Lemma~13.4]{ant26p2}, the comparison with Haar-random lattices \cite[Proposition~13.5]{ant26p2}, the query procedure with distortion, sparsification and randomized rounding \cite[Algorithm~14.1, Theorem~14.4, Proposition~14.7]{ant26p2}, the passage to the dual lattice \cite[Section~15]{ant26p2}, and the reduction \cite[Section~16]{ant26p2}. We follow it step by step, with the dictionary of Section~\ref{sec:prelim}.

\paragraph{What is new.} New here are: (i) for $\HSVP^\pm$ the short element $w_K$ is not needed, since primal answers on the query $Y$ are mapped into $M'\subseteq M$ by $y\mapsto\tilde Uy$, and dual answers pass through the involution $L\mapsto AL^*$ (Section~\ref{sec:dual}); (ii) for ideal and module lattices, a formula for the joint law of the query and of the distortion that is exact up to a factor $1\pm2^{-9n}$ (Theorem~\ref{thm:joint}, the module form of \cite[Theorem~14.4]{ant26p2}), in place of the approximate counting and the heuristic step in Gentry's analysis; (iii) a rigorous bound on the efficiency, uniform in $N$ (Lemmas~\ref{lem:mertens}, \ref{lem:accept} and~\ref{lem:residue}); (iv) the comparison with the invariant measure over all Steinitz classes, with control of the cusp by a direct count in place of Siegel's mean value theorem (Section~\ref{sec:W}); (v) every module rank $r\ge2$; and (vi) the absence of ERH and of a factoring oracle. Charles \cite{cha18} samples uniformly random factored ideals of bounded norm in a fixed number field, also after Kalai; we do not use his result.

\paragraph{Comparison.} To our knowledge, Theorem~\ref{thm:main} is the first classical worst-case to average-case reduction for ideal or module lattices whose average case is a lattice problem on random ideal or module lattices and that uses neither ERH nor a factoring oracle. Its worst case is SIVP, its average case is $\HSVP^\pm$, the rank is preserved, and the distribution of the queries is within $2^{3-4n}$ of the invariant measure after a perturbation of width $2^{-6n}$ (Theorem~\ref{thm:haar}). The comparisons are as follows.
\begin{itemize}
\item De Boer, Ducas, Pellet-Mary and Wesolowski \cite[Theorem~4.5]{bdpmw20} reduce Hermite-SVP on every ideal lattice of a number field to Hermite-SVP on ideal lattices drawn from (a discretization of) the uniform distribution on the Arakelov class group, classically and without a factoring oracle, under ERH; for cyclotomic fields of prime-power conductor, which include ours, and assuming that the class number $h^+$ of the maximal real subfield is at most $(\log N)^N$, the loss in the approximation factor is $\tilde O(\sqrt N)$. Corollary~\ref{cor:rank1} needs neither hypothesis, and its loss is $O(N^6)$. Its worst case is SIVP, which in rank one agrees with SVP and, up to a factor $\sqrt N$, with Hermite-SVP; its average case is $\HSVP^\pm$ on $W_{\cO,1}$.
\item De Boer, Page, Toma and Wesolowski \cite{dbptw25} prove a worst-case to average-case reduction for SIVP on module lattices of a fixed rank $r\ge2$, with average case the discretized invariant measure and polynomially bounded loss, under ERH. De Boer, Bombar, Page and van Woerden \cite{dbbpvw26} prove a worst-case to average-case reduction inside special genera of Hermitian lattices of a fixed rank over cyclotomic fields, under GRH. Theorem~\ref{thm:main} holds in every rank, preserves the rank, and assumes neither hypothesis; its loss $720\,nN(50n^4)^{1/r}$ is not optimized.
\item Gentry \cite{gen09,gen10} and Felderhoff, Pellet-Mary, Stehl\'e and Wesolowski \cite{fpmsw23} use a factoring oracle, hence quantum computation, and the latter also ERH; their average case is a distribution on prime ideals.
\item D\"uzl\"u and Kr\"amer \cite{dk22} develop a framework of Hecke operators and automorphic forms on spaces of module lattices, with a convergence criterion for random walks; they state no unconditional reduction.
\item The reductions of \cite{lm06,pr07,lpr13,ls15} have Ring- or Module-SIS or LWE as their average case.
\end{itemize}

\subsection{Model of computation and organization}\label{sec:model}

As in \cite[Sections~13--16]{ant26p2} (see \cite[p.~57]{ant26p2}), the algorithms are described with real numbers and with exact samples from discrete Gaussian, continuous Gaussian and Bernoulli distributions; \cite[Appendix~A.3]{ant26p2} replaces these by rational numbers and random bits for general lattices, and we do not write out the module version. The samplers used here are of the same kinds: discrete Gaussians on $h_0M_r(\cO)$, which is $\sqrt N h_0$ times an orthonormal copy of $\Z^d$ and hence a product of one-dimensional ones, on $S^{-1}M'$ and on cosets of $L$; Bernoulli variables with parameters $\omega(\cdot)$; and, new here, uniform random integers in Kalai's process, uniform elements of finite abelian groups given in Smith normal form, and factorizations of $x^N+1$ over $\F_p$. These three are exact but Las Vegas: uniform integers are obtained from random bits by rejection, Kalai's process has expected length at most $2+\ln B$ (Lemma~\ref{lem:kalai}), and the Cantor--Zassenhaus algorithm \cite{cz81} has expected polynomial running time. Accordingly the running times below are expected running times. Truncating each of these subroutines at a number of steps polynomial in an integer $p$ and in the bit lengths, and failing the run in that case, changes the law of a run by at most a polynomial times $2^{-p}$ in statistical distance; with $p=Cn$ this is absorbed in the terms $e^{-20n}$ of Proposition~\ref{prop:query}(d) by the coupling argument of \cite[Appendix~A.3]{ant26p2}, and gives a strict polynomial bound on the running time at the cost of an additional failure probability $2^{-n}$. We do not write out these details.

Section~\ref{sec:prelim} collects notation and the facts used from \cite{ant26p2}. Section~\ref{sec:modules} treats Hom lattices, the invariant measure and the unfolding identity, Section~\ref{sec:sparsify} the exact sampler for submodules, Section~\ref{sec:W} the distribution $W_{\cO,r}$, Section~\ref{sec:query} the query procedure, and Section~\ref{sec:dual} the passage to the dual lattice. Section~\ref{sec:reduction} proves Theorem~\ref{thm:main} and the corollaries, Section~\ref{sec:residue} gives the lower bound for $\rho_K$, and Section~\ref{sec:open} lists open questions.

\section{Notation and facts from paper 2}\label{sec:prelim}

\paragraph{The coefficient embedding.} Multiplication by $x$ acts on $\KR=\R^N$ by $(a_0,\dots,a_{N-1})\mapsto(-a_{N-1},a_0,\dots,a_{N-2})$, a signed permutation, hence orthogonally, and coordinatewise on $\KR^r=\R^n$. So $\langle xu,v\rangle=\langle u,x^{-1}v\rangle$, and the dual $Y^*$ of a module lattice $Y$ is a module lattice. For $a\in\KR$ and $v\in\KR^r$ we have $\|av\|\le\|a\|_1\|v\|\le\sqrt N\|a\|\|v\|$. The canonical embedding of $\KR$ into $\C^N$ is $\sqrt N$ times an isometry onto its image, so by the inequality between the arithmetic and geometric means, $\Nm(a)\le\|a\|^N$ for $a\in\KR$, where $\Nm(a)$ is the absolute value of the determinant of multiplication by $a$. A nonzero fractional ideal $\fb$ has covolume $\Nm\fb$ in $\KR=\R^N$, and $\Nm(b)\ge\Nm\fb$ for $b\in\fb\setminus\{0\}$. Hence $\lambda_1(\fd^r)\ge\Nm(\fd)^{1/N}$ for a nonzero integral ideal $\fd$, and
\begin{equation}\label{eq:rank1}
\lambda_1(Y)\ge\det(Y)^{1/N}\qquad\text{for every module lattice $Y=a\fb$ of rank one},
\end{equation}
because $\|ab\|\ge\Nm(ab)^{1/N}\ge(\Nm(a)\Nm\fb)^{1/N}=\det(Y)^{1/N}$ for $b\in\fb\setminus\{0\}$. In rank one also $\lambda_1(Y)=\lambda_N(Y)$, as the vectors $x^kv$, $0\le k<N$, are linearly independent and have norm $\|v\|$; and $\lambda_1(Y)\le\sqrt N\det(Y)^{1/N}$ by Minkowski's theorem.

\paragraph{The space $\Mf$.} Let $\Mf=M_r(\KR)$, which we identify with the space of real $n\times n$ matrices that commute with $x$; it is closed under transposition, as $x^{\mathsf T}=x^{-1}$, and has dimension $d=r^2N$. It carries the Frobenius inner product $\langle U,V\rangle_{\mathrm F}=\operatorname{tr}(U^{\mathsf T}V)$, the Lebesgue measure $dU$ of $\R^{n\times n}$ restricted to $\Mf$, the operator norm $\|U\|$, and $\rho_s(U)=\exp(-\pi\Fr U^2/s^2)$. Let $e_1,\dots,e_r$ be the standard $\KR$-basis of $\KR^r$. The real columns of $U\in\Mf$ are the vectors $x^kUe_j$, so
\begin{equation}\label{eq:frob}
\langle U,V\rangle_{\mathrm F}=N\sum_{j=1}^r\langle Ue_j,Ve_j\rangle ,
\end{equation}
and $U\mapsto(Ue_1,\dots,Ue_r)$ is $\sqrt N$ times an isometry from $\Mf$ onto $(\R^n)^r$. Left or right multiplication by $B\in G=\Mf^\times$ on $\Mf$ has determinant of absolute value $|\det B|^r$, where $\det$ is the determinant of a real $n\times n$ matrix. The Haar measure of $G$ is $|\det U|^{-r}dU$; it is invariant under left and right translations, inversion and transposition. The lattice $M_r(\cO)=\Mf\cap\Z^{n\times n}$ has the orthogonal basis $x^kE_{ij}$ of vectors of Frobenius norm $\sqrt N$, so it is $\sqrt N$ times an orthonormal copy of $\Z^d$, and $\det M_r(\cO)=N^{d/2}$. For $Y,\Gamma\in\cL$ let $\HomO(Y,\Gamma)=\{U\in\Mf:UY\subseteq\Gamma\}$. We put $\vr=1/(10\sqrt n)$, which is the number $r$ of \cite[Section~13]{ant26p2}, and $\varphi(U)=\vr^{-d}\rho_\vr(U-\Id)$ for $U\in\Mf$.

The proofs follow \cite[Sections~13--16]{ant26p2} with the dictionary $\R^{n\times n}\to\Mf$; $n^2$, as a dimension, $\to d$; $\mathrm{GL}_n(\R)\to G$; $\Hom\to\HomO$; sublattices of finite index $\to$ submodules of finite index; weights $[\Gamma:\Gamma']^{-n}\to[\Gamma:\Gamma']^{-r}$; $Z_n\to Z_K$; and the rows or columns of an $n\times n$ matrix $\to$ the $r$ vectors $Ue_j$.

\paragraph{Facts used from paper 2.} We use the following statements of \cite{ant26p2} as printed. Let $B(t)=t\sqrt{2\pi e}\,e^{-\pi t^2}$, and for a basis $B$ with Gram--Schmidt vectors $\tilde b_i$ let $\|\tilde B\|=\max_i\|\tilde b_i\|$.
\begin{itemize}
\item \cite[Fact~2.1(a)]{ant26p2}: the LLL algorithm computes in polynomial time from a basis of a rational lattice $X$ of rank $k$ a Siegel-reduced basis $b_1,\dots,b_k$, for which $\|b_i\|\le\sqrt k\|\tilde B\|$ and $2^{-(k-i)/2}\|\tilde b_i\|\le\lambda_i(X)\le\max_{l\le i}\|b_l\|\le2^{(i-1)/2}\|\tilde b_i\|$. \cite[Fact~2.1(c)]{ant26p2}: a basis of $X$ whose first vectors form a basis of $X\cap V$, for a given subspace $V$, can be computed in polynomial time. \cite[Fact~2.1(e)]{ant26p2}: $\lambda_1(X)\le\sqrt k\,\nd(X)$ and $1\le\lambda_1(X^*)\lambda_k(X)\le k$.
\item \cite[Fact~2.3(a)]{ant26p2} (Poisson summation): for a lattice $\Lambda$ of rank $k$ with span $V$ and $c\in V$, $\rho_s(\Lambda+c)\in\frac{s^k}{\det\Lambda}[1-\varepsilon,1+\varepsilon]$ with $\varepsilon=\rho_{1/s}(\Lambda^*\setminus\{0\})$. \cite[Fact~2.3(b)]{ant26p2} (tails): for $t\ge1/\sqrt{2\pi}$, every vector $c$ and every integer $k'\ge k$, the points $z\in\Lambda+c$ with $\|z\|\ge t\sqrt{k'}s$ have mass at most $B(t)^{k'}\rho_s(\Lambda)$ under $\rho_s$. \cite[Fact~2.3(e)]{ant26p2}: discrete Gaussians $D_{\Lambda+c,s}$ can be sampled in expected polynomial time from a basis $B$ of $\Lambda$ if $s\ge\|\tilde B\|\sqrt{\ln(2k+4)/\pi}$.
\item \cite[Definition~3.1]{ant26p2}: $\Lambda$ is \emph{$s$-smooth relative to $\varepsilon$} if $\rho_{1/s}(W)\le(1+\varepsilon)^{\operatorname{rk}W}$ for every sublattice $W$ of $\Lambda^*$. \cite[Lemma~3.2]{ant26p2}: (Linear images) if $\Lambda$ is $s$-smooth, $A$ is a linear map on $\spn\Lambda$ with $\|A\|\le\mu$, and $A\Lambda\subseteq\Lambda'\subseteq\spn A\Lambda$, then $\Lambda'$ is $\mu s$-smooth; (Extensions) if a primitive sublattice $\Lambda_1$ and the quotient $\Lambda/\Lambda_1$ are $s$-smooth, so is $\Lambda$; (e) if $\eta_\varepsilon(\Lambda)\le s$, then $\Lambda$ is $s$-smooth.
\item \cite[Lemma~5.3(c)]{ant26p2}: if $\Lambda$ has span $W$, $c\in W$, $z\sim D_{\Lambda+c}$ and $\rho_{\sqrt2}(\Lambda^*\setminus\{0\})\le0.009$, then $\Pr[z\in\cX]\le0.72$ for every affine subspace $\cX\subsetneq W$. \cite[Corollary~5.4(a)]{ant26p2}: if $\Lambda$ is $s$-smooth of rank $k$, $\varepsilon'=(1+\varepsilon)^k-1$, $\mu\ge1$ and $\sigma\ge\sqrt2\mu s$, then $\rho_{\sqrt2}((\sigma^{-1}\Lambda)^*\setminus\{0\})\le\varepsilon'^{\mu^2}$.
\item \cite[Lemma~13.1(a),(b)]{ant26p2}, with $\vartheta=289^n\exp(-9\pi t^2/(16s^2))$ for $s,t>0$: (b) for every lattice $\Lambda\subset\R^{n\times n}$ and every $A\in\R^{n\times n}$, the points $Z\in\Lambda+A$ with $\|Z\|\ge t$ have mass at most $\vartheta\rho_s(\Lambda)$ under $\rho_s$; (a) for every linear subspace $\mathfrak V\subseteq\R^{n\times n}$ of dimension $d'$, $\int_{Z\in\mathfrak V,\|Z\|\ge t}\rho_s(Z)\,dZ\le\vartheta s^{d'}$. Part (a) is printed for $\mathfrak V=\R^{n\times n}$; its proof bounds the integral of $\rho_s(Z-csE)$, $E=xy^{\mathsf T}$, which over an affine subspace of dimension $d'$ is at most $s^{d'}$, so it gives (a) for $\mathfrak V$.
\end{itemize}
We also use \cite[Lemma~3.2]{mr07}: $\eta_{2^{-k}}(\Lambda)\le\sqrt k/\lambda_1(\Lambda^*)$ for a lattice $\Lambda$ of rank $k$.

\section{Module lattices: Hom lattices, the invariant measure, unfolding}\label{sec:modules}

\begin{lemma}[Structure]\label{lem:structure}
\begin{itemize}
\item[(a)] Every $Y\in\cL$ is a finitely generated projective $\cO$-module of rank $r$, and $Y=A(\cO^{r-1}\oplus\fa)$ for some $A\in G$ and some nonzero ideal $\fa\subseteq\cO$.
\item[(b)] A subgroup of finite index of some $\Gamma\in\cL$ that is stable under $x$ lies in $\cL$.
\item[(c)] $G$ acts on $\cL$ with finitely many orbits, and the stabilizer of $Y$ is $\operatorname{Aut}_{\cO}(Y)$, a discrete subgroup of $G$.
\item[(d)] For $Y,\Gamma\in\cL$, $\HomO(Y,\Gamma)$ is a lattice of rank $d$ in $\Mf$, and
\begin{equation}\label{eq:dethom}
\det\HomO(Y,\Gamma)=N^{d/2}\Bigl(\frac{\det\Gamma}{\det Y}\Bigr)^r .
\end{equation}
\end{itemize}
\end{lemma}

\begin{proof}
(a) $Y$ is torsion-free and finitely generated over the Dedekind domain $\cO$, hence projective, and $Y\otimes_\Z\Q$ has dimension $n$ over $\Q$, hence dimension $r$ over $K$. By Steinitz's theorem (see \cite[Section~1.2]{coh00}), $Y\cong\cO^{r-1}\oplus\fa$; an $\cO$-isomorphism $\cO^{r-1}\oplus\fa\to Y$ extends $\R$-linearly to a bijection $\KR^r\to\R^n$ that commutes with $x$, that is, to an element of $G$. (b) is clear. (c) By (a) and Steinitz's theorem the orbits correspond to the ideal classes; the stabilizer preserves the lattice $Y$.

(d) Write $Y=A(\cO^{r-1}\oplus\fa)$ and $\Gamma=B(\cO^{r-1}\oplus\fb)$. Then $\HomO(Y,\Gamma)=BHA^{-1}$, where $H$ is the set of matrices $(h_{ij})$ with $h_{ij}\in Q_iP_j^{-1}$, $P_j\in\{\cO,\fa\}$ and $Q_i\in\{\cO,\fb\}$ the summands. In the coordinates $(\R^N)^{r\times r}$ the covolume of $H$ is $\prod_{i,j}\Nm(Q_i)/\Nm(P_j)=(\Nm\fb/\Nm\fa)^r$, as a fractional ideal $\fc\subset\KR=\R^N$ has covolume $\Nm\fc$; this equals $(\det(\cO^{r-1}\oplus\fb)/\det(\cO^{r-1}\oplus\fa))^r$. By \eqref{eq:frob} the Frobenius covolume is $N^{d/2}$ times this, and multiplication by $B$ on the left and by $A^{-1}$ on the right multiplies covolumes by $|\det B|^r|\det A|^{-r}$.
\end{proof}

\begin{definition}[The invariant measure $\nu$]\label{def:nu}
On each orbit $G\cdot P\subseteq\cL$ let $\nu$ be the measure with
\begin{equation}\label{eq:nu}
\int_G h(A)\,|\det A|^{-r}\,dA=Z_K\,N^{d/2}\int_{G\cdot P}\sum_{A:\,AP=Y}h(A)\,d\nu(Y)\qquad\text{for all measurable }h\ge0\text{ on }G,
\end{equation}
and let $\nu$ be the sum of these measures over the finitely many orbits.
\end{definition}

Equivalently, on $G\cdot P$ the measure $\nu$ is $(Z_KN^{d/2})^{-1}$ times the image under $A\mapsto AP$ of the Haar measure restricted to a measurable fundamental domain for the right action of the discrete group $\operatorname{Aut}_{\cO}(P)$. It does not depend on the base point $P$, because the Haar measure is right-invariant. It is invariant under $G$, in particular under the dilations $Y\mapsto tY$, $t>0$, and under $Y\mapsto Y^*$, because $(AP)^*=A^{-\mathsf T}P^*$ and $A\mapsto A^{-\mathsf T}$ preserves the Haar measure.

\begin{lemma}[Unfolding over submodules; module form of {\cite[Lemma~13.4]{ant26p2}}]\label{lem:unfold}
Let $\Gamma\in\cL$ and let $F\ge0$ be measurable on $\cL\times G$. Then
\begin{equation}\label{eq:unfold}
\frac1{Z_K}\sum_{\Gamma'}[\Gamma:\Gamma']^{-r}\int_G F(U^{-1}\Gamma',U)\,dU=\int_{\cL}\det\HomO(Y,\Gamma)\sum_UF(Y,U)\,d\nu(Y),
\end{equation}
where $\Gamma'$ runs over the $\cO$-submodules of $\Gamma$ of finite index, $U$ over the nonsingular elements of $\HomO(Y,\Gamma)$, and $dU$ is Lebesgue measure on $\Mf$.
\end{lemma}

\begin{proof}
Fix an orbit $G\cdot P$ and a submodule $\Gamma'\subseteq\Gamma$ of finite index in it, and fix $V_0\in G$ with $V_0P=\Gamma'$. Substitute $U=V_0A^{-1}$. As $|\det U|^{-r}dU$ is invariant under inversion and translations, $dU=|\det V_0|^r|\det A|^{-r}\cdot|\det A|^{-r}dA$, and $U^{-1}\Gamma'=AP$. By \eqref{eq:nu},
\[
\int_GF(U^{-1}\Gamma',U)\,dU=Z_KN^{d/2}\int_{G\cdot P}\sum_{A:\,AP=Y}F(Y,V_0A^{-1})\,|\det V_0|^r|\det A|^{-r}\,d\nu(Y).
\]
Here $|\det V_0|=[\Gamma:\Gamma']\det\Gamma/\det P$ and $|\det A|=\det Y/\det P$, so $[\Gamma:\Gamma']^{-r}|\det V_0|^r|\det A|^{-r}=(\det\Gamma/\det Y)^r=N^{-d/2}\det\HomO(Y,\Gamma)$ by \eqref{eq:dethom}. As $A$ runs over the solutions of $AP=Y$, $U=V_0A^{-1}$ runs over the isomorphisms $Y\to\Gamma'$ in $G$. Sum over the $\Gamma'$ in the orbit: the pairs consisting of $\Gamma'$ and an isomorphism $Y\to\Gamma'$ are exactly the nonsingular $U\in\HomO(Y,\Gamma)$, with $\Gamma'=UY$, which is a submodule of finite index isomorphic to $Y$. Sum over the orbits; all terms are nonnegative.
\end{proof}

\begin{lemma}[Hermite normal form along a flag; module form of {\cite[Lemma~13.2(a)]{ant26p2}}]\label{lem:flag}
Let $\Gamma\in\cL$ and $0=\Gamma_0\subset\Gamma_1\subset\dots\subset\Gamma_r=\Gamma$ be submodules with $\Gamma_j=\Gamma\cap\spn_\R\Gamma_j$ of rank $jN$, and put $\Lambda_j=\Gamma_j/\Gamma_{j-1}$, a projective module of rank one. For a submodule $\Gamma'\subseteq\Gamma$ of finite index let $\Gamma'_j=\Gamma'\cap\Gamma_j$, and let $\fd_j(\Gamma')$ be the integral ideal with $(\Gamma'_j+\Gamma_{j-1})/\Gamma_{j-1}=\fd_j\Lambda_j$.
\begin{itemize}
\item[(a)] $[\Gamma:\Gamma']=\prod_j\Nm\fd_j(\Gamma')$.
\item[(b)] For nonzero integral ideals $\fd_1,\dots,\fd_r$ there are exactly $\prod_j\Nm(\fd_j)^{r-j}$ submodules $\Gamma'$ with $\fd_j(\Gamma')=\fd_j$ for all $j$. Given $\Gamma'_{j-1}$, the admissible $\Gamma'_j$ are the preimages in $E_j$, the preimage of $\fd_j\Lambda_j$ in $\Gamma_j$, of the complements of $T_j=\Gamma_{j-1}/\Gamma'_{j-1}$ in $E_j/\Gamma'_{j-1}$; these form a torsor under $\HomO(\fd_j\Lambda_j,T_j)$, a group with $|T_j|=\prod_{i<j}\Nm\fd_i$ elements.
\item[(c)] For every function $f\ge0$ on the positive integers and every nonzero integral ideal $\fd$,
\[
\frac1{Z_K}\sum_{\Gamma':\,\fd_1(\Gamma')=\fd}[\Gamma:\Gamma']^{-r}f([\Gamma:\Gamma'])=\Nm(\fd)^{-1}\,\mathbb E\,f(\Nm\fd\cdot\Nm\fd_*),
\]
where $\fd_*=\fd_2\cdots\fd_r$ for independent random ideals $\fd_j$ with $\Pr[\fd_j=\fa]=\Nm(\fa)^{-j}/\zeta_K(j)$, and $\fd_*=\cO$ if $r=1$.
\end{itemize}
\end{lemma}

\begin{proof}
The submodules of finite index of a projective module $\Lambda$ of rank one are the modules $\fd\Lambda$, with $[\Lambda:\fd\Lambda]=\Nm\fd$; this defines $\fd_j$ and gives (a), since $\Gamma'_j/\Gamma'_{j-1}\cong\fd_j\Lambda_j$. (b) The conditions $\Gamma'_j\cap\Gamma_{j-1}=\Gamma'_{j-1}$ and $\Gamma'_j+\Gamma_{j-1}=E_j$ say that $\Gamma'_j/\Gamma'_{j-1}$ is a complement of $T_j$ in $E_j/\Gamma'_{j-1}$. The extension $0\to T_j\to E_j/\Gamma'_{j-1}\to\fd_j\Lambda_j\to0$ splits, as the quotient is projective, and its complements are the images of its sections, a torsor under $\HomO(\fd_j\Lambda_j,T_j)\cong(\fd_j\Lambda_j)^{-1}\otimes_{\cO}T_j$, which has $|T_j|$ elements (localize). Multiplying the counts over $j$ gives $\prod_j\prod_{i<j}\Nm\fd_i=\prod_i\Nm(\fd_i)^{r-i}$. (c) By (a) and (b), $\sum_{\Gamma'}[\Gamma:\Gamma']^{-r}f([\Gamma:\Gamma'])=\sum_{(\fd_j)}\prod_j\Nm(\fd_j)^{-j}f(\prod_j\Nm\fd_j)$, and $\prod_{j\ge2}\Nm(\fd_j)^{-j}=Z_K\Pr[(\fd_2,\dots,\fd_r)]$.
\end{proof}

\section{Exact sparsification}\label{sec:sparsify}

\begin{lemma}[Prime ideals of $\cO$]\label{lem:primes}
The prime ideal $(x+1)$ above $2$ has norm $2$. For an odd prime $p$ let $f_p$ be the order of $p$ in $(\Z/2N\Z)^\times$ and $g_p=N/f_p$; then $x^N+1\equiv h_1\cdots h_{g_p}\bmod p$ with distinct irreducible $h_i$ of degree $f_p$, the prime ideals above $p$ are $(p,h_i(x))$, and they have norm $p^{f_p}\equiv1\bmod 2N$. In particular at most $N$ prime ideals have a given norm, and for $N\ge2$
\begin{equation}\label{eq:sq}
\sum_{\fp\nmid2}\Nm(\fp)^{-2}\le N\sum_{k\ge1}(2Nk)^{-2}=\frac{\zeta(2)}{4N}\le0.21,\qquad \zeta_K(2)<2,\qquad Z_K\le2.4 .
\end{equation}
For $N=1$, $\sum_{p\text{ odd}}p^{-2}<0.21$, $\zeta(2)<2$ and $Z_K<2.3$.
\end{lemma}

\begin{proof}
The description of the prime ideals is Dedekind--Kummer's theorem, as $\cO=\Z[x]/(x^N+1)$ is the maximal order and $x^N+1$ is separable modulo odd $p$; modulo $2$, $x^N+1\equiv(x+1)^N$. The norms $q=p^{f_p}$ of the prime ideals not above $2$ satisfy $q\equiv1\bmod2N$ and $q\ge2N+1$, so the $k$-th smallest possible norm exceeds $2Nk$. For $N\ge2$: by $-\ln(1-t)\le t/(1-t)$, $\zeta_K(2)\le\frac43\exp(1.05\cdot0.21)<2$; and $Z_K\le\prod_{\fp}\prod_{j\ge2}(1-\Nm\fp^{-j})^{-1}$, where the prime above $2$ contributes $\prod_{j\ge2}(1-2^{-j})^{-1}\le1.74$ and every other prime, of norm $q\ge5$, contributes at most $\exp(1.31q^{-2})$, so $Z_K\le1.74\,e^{1.31\cdot0.21}\le2.4$. For $N=1$ these are numerical facts, and $\prod_{j\ge2}\zeta(j)<2.3$ \cite[Section~13]{ant26p2}.
\end{proof}

For an integer $X\ge2$ let
\[
P_X=\prod_{\Nm\fp\le X}(1-\Nm\fp^{-1}),\qquad \kappa_X=\prod_{\Nm\fp\le X}\ \prod_{j=1}^r(1-\Nm\fp^{-j}),
\]
products over the prime ideals of $\cO$ of norm at most $X$. Then $\kappa_XZ_K\ge P_X$, since $\zeta_K(j)\prod_{\Nm\fp\le X}(1-\Nm\fp^{-j})=\prod_{\Nm\fp>X}(1-\Nm\fp^{-j})^{-1}\ge1$.

\begin{lemma}[Kalai's process {\cite{kal03}}]\label{lem:kalai}
For an integer $B\ge2$ let $s_0=B$, and let $s_{i+1}$ be uniform in $\{1,\dots,s_i\}$, until $s_i=1$. For $2\le v\le B$ let $\mu_v$ be the number of $i\ge1$ with $s_i=v$. Then the $\mu_v$ are independent, $\Pr[\mu_v=k]=v^{-k}(1-1/v)$ for $k\ge0$, and the expected number of draws is $1+\sum_{v=2}^B\frac1{v-1}\le2+\ln B$.
\end{lemma}

\begin{proof}
This is the argument of \cite{kal03}: a uniform element of $\{1,\dots,v\}$ equals $v$ with probability $1/v$ and is otherwise uniform in $\{1,\dots,v-1\}$. So the process is equivalent to recording, for $v=B,B-1,\dots,2$ in turn, the value $v$ a number of times with the stated geometric law, independently, and then drawing $1$. The number of draws is $1+\sum_v\mu_v$, and $\mathbb E\mu_v=1/(v-1)$.
\end{proof}

\begin{lemma}[Exact sparsification]\label{lem:sparsify}
There is a probabilistic algorithm $\mathrm{Sparsify}$ that, given a basis $B\in\Q^{n\times n}$ of a module lattice $M$ and an integer $X\ge2$, returns a basis of a random submodule $M'\subseteq M$ of finite index such that
\begin{equation}\label{eq:sparsify}
\Pr[M'=M'']=\kappa_X\,[M:M'']^{-r}\qquad\text{for every submodule }M''\subseteq M\text{ with }[M:M'']\le X .
\end{equation}
It has two stages. The first draws nonzero integral ideals $\fd_1,\dots,\fd_r$ in factored form, and with them the index $[M:M']=\prod_j\Nm\fd_j$; it uses uniform random integers, Las Vegas factorization of polynomials over finite fields and exact integer arithmetic, in expected time polynomial in $n$ and $\ln X$. The second builds $M'$ in time polynomial in the bit lengths of $B$ and of $\prod_j\Nm\fd_j$.
\end{lemma}

\begin{proof}
\emph{Exponents.} For $j=1,\dots,r$ and $i=1,\dots,N$ run Kalai's process from $X^j$, independently, and let $\mu^{(j,i)}_v$ be its multiplicities. For each value $v$ that occurs, decide whether $v=q^j$ with $q=p^{f_p}$ for an odd prime $p$, or $q=2$ (integer roots, a perfect-power test, the deterministic primality test of \cite{aks04}, and the order of $p$ modulo $2N$). If so, and $\fp_1,\dots,\fp_{g_p}$ are the prime ideals above $p$ in a fixed order (Lemma~\ref{lem:primes}; their generators $h_i$ are found by the Cantor--Zassenhaus algorithm \cite{cz81}), put $e_{\fp_i,j}=\mu^{(j,i)}_{q^j}$ for $1\le i\le g_p$; all other exponents are $0$. Distinct pairs $(\fp,j)$ read distinct pairs (run, value): the prime ideals above the same $p$ use distinct runs, as $g_p\le N$, and distinct $p$ give distinct values $q^j$. By Lemma~\ref{lem:kalai}, the exponents $e_{\fp,j}$, for $\Nm\fp\le X$ and $1\le j\le r$, are independent with $\Pr[e_{\fp,j}=k]=\Nm(\fp)^{-jk}(1-\Nm(\fp)^{-j})$, and no prime ideal of norm above $X$ occurs. Put $\fd_j=\prod_\fp\fp^{e_{\fp,j}}$. Then
\begin{equation}\label{eq:ideals}
\Pr[(\fd_1,\dots,\fd_r)=(\fa_1,\dots,\fa_r)]=\kappa_X\prod_j\Nm(\fa_j)^{-j}
\end{equation}
for all tuples of nonzero integral ideals whose prime factors have norm at most $X$. The expected total length of the processes is at most $N\sum_{j=1}^r(2+j\ln X)$.

\emph{Submodule.} Let $M_j=M\cap(\KR^j\times0)$, of rank $jN$ as $M$ is rational, computed by \cite[Fact~2.1(c)]{ant26p2}, and $\Lambda_j=M_j/M_{j-1}$. For $j=1,\dots,r$, given $M'_{j-1}$: compute $E_j$, the preimage of $\fd_j\Lambda_j$ in $M_j$; compute one $\cO$-linear section $s$ of the surjection $E_j/M'_{j-1}\to\fd_j\Lambda_j$, by solving an integer linear system, which is solvable because $\fd_j\Lambda_j$ is projective; draw $h$ uniformly from $\HomO(\fd_j\Lambda_j,T_j)$, $T_j=M_{j-1}/M'_{j-1}$, which is the kernel of $h\mapsto h\circ x-x\circ h$ on the finite abelian group $\Hom_\Z(\fd_j\Lambda_j,T_j)$ and is computed by the Smith normal form \cite[Section~2.4]{coh93}; and let $M'_j$ be the preimage in $E_j$ of $(s+h)(\fd_j\Lambda_j)$. By Lemma~\ref{lem:flag}(b), given $(\fd_j)_j$, the module $M'=M'_r$ is uniform among the $\prod_j\Nm(\fd_j)^{r-j}$ submodules $M''$ with $\fd_j(M'')=\fd_j$ for all $j$. With \eqref{eq:ideals},
\[
\Pr[M'=M'']=\kappa_X\prod_j\Nm\fd_j(M'')^{-j}\cdot\prod_j\Nm\fd_j(M'')^{-(r-j)}=\kappa_X[M:M'']^{-r}
\]
whenever all prime factors of the ideals $\fd_j(M'')$ have norm at most $X$, which holds if $[M:M'']=\prod_j\Nm\fd_j(M'')\le X$.
\end{proof}

\begin{lemma}[A Mertens-type bound, uniform in $N$]\label{lem:mertens}
For every integer $X\ge16$,
\[
P_X\ge\frac1{12\,N^{2.05}\ln^2X}.
\]
\end{lemma}

\begin{proof}
As $-\ln(1-t)\le t+t^2$ for $0\le t\le\frac12$, $-\ln P_X\le\sum_{\Nm\fp\le X}(\Nm\fp^{-1}+\Nm\fp^{-2})$. The prime ideal above $2$ contributes $\frac34$, and the other squares contribute at most $0.21$ by Lemma~\ref{lem:primes}. It remains to bound $\sum\Nm\fp^{-1}$ over the prime ideals $\fp\nmid2$ of norm at most $X$, sorted by $f=f_p$.

\emph{$f=1$.} These are $N$ prime ideals of norm $p$ for each prime $p\equiv1\bmod2N$. By the Brun--Titchmarsh inequality in the form of Montgomery and Vaughan \cite[Theorem~2]{mv73}, $\pi(y;2N,1)\le2y/(N\ln(y/2N))$ for $y>2N$, as $\varphi(2N)=N$. With the trivial bound $\pi(t;2N,1)\le t/(2N)$ for $t\le2Ne^2$ and partial summation,
\[
N\!\!\sum_{\substack{p\le X\\ p\equiv1\ (2N)}}\!\!\frac1p\le\frac{N\pi(X;2N,1)}X+\int_{2N}^{2Ne^2}\frac{dt}{2t}+\int_{2Ne^2}^X\frac{2\,dt}{t\ln(t/2N)}\le\frac12+1+2\ln\ln X-2\ln2\le2\ln\ln X+1.5,
\]
where the last integral is omitted if $X<2Ne^2$.

\emph{$f\ge2$.} Then $N\ge2$, $f$ is a power of two, and the residues $a$ modulo $2N$ with $a^f\equiv1$ number at most $2f$. Primes $p<2N$ of order $f$ are at most $2f$ in number, and each has $p^f\ge2N+1$. Primes $p>2N$ of order $f$ lie in at most $2f$ residue classes, so $\sum p^{-f}\le2f\sum_{k\ge1}(2Nk)^{-f}\le2f\zeta(2)(2N)^{-f}$. As each such $p$ carries $N/f$ prime ideals of norm $p^f$, these contribute at most $\frac Nf[\frac{2f}{2N+1}+2f\zeta(2)(2N)^{-f}]\le1+\frac{\zeta(2)}{2N}\le1.42$ for each of the at most $\log_2N$ values of $f$.

In total $-\ln P_X\le2\ln\ln X+1.42\log_2N+2.46$; and $e^{2.46}<12$, $1.42/\ln2<2.05$.
\end{proof}

\begin{remark}
For $N=1$ the bound of Lemma~\ref{lem:mertens} is a weak form of Mertens' theorem. Gentry \cite[Section~18.2]{gen09} bounds the acceptance rate of his sampler by an analogue of Mertens' theorem for a fixed number field; the uniformity in $N$ of Lemma~\ref{lem:mertens} is what makes the number of queries in Theorem~\ref{thm:main} polynomial in $N$.
\end{remark}

\section{The distribution \texorpdfstring{$W_{\cO,r}$}{W} and the invariant measure}\label{sec:W}

Let $\vr_0=2^{-6n}$ and $\varphi_0(U)=\vr_0^{-d}\rho_{\vr_0}(U-\Id)$ on $\Mf$. For a function $\varpi\ge0$ on $(0,\infty)$ and $S'>0$ put
\[
c_W^\varpi(S')=\frac1{Z_K}\sum_Lm^{-r}\varpi(m/S'^n),
\]
where $L$ runs over the submodules of $\cO^r$ of finite index and $m=[\cO^r:L]$; so $c_W=c_W^\omega(S)$.

\begin{lemma}[Submodules with a short vector]\label{lem:count}
Let $S'\ge2$ and $1\le R\le S'$ be real. Then
\[
\frac1{Z_K}\sum_{\substack{L:\ m/S'^n\in(1/8,8)\\ \lambda_1(L)<R}}m^{-r}\le16e\,(2+n\ln S')^N\,(3R/S')^n .
\]
\end{lemma}

\begin{proof}
For $v\in\cO^r\setminus\{0\}$ let $\fc(v)=\sum_iv_i\cO$, so that $Kv\cap\cO^r=\fc(v)^{-1}v$. Take a flag as in Lemma~\ref{lem:flag} with $\Gamma=\cO^r$ and $\Gamma_1=\fc(v)^{-1}v$. Then $L\cap Kv=\fd_1(L)\fc(v)^{-1}v$, so $v\in L$ if and only if $\fd_1(L)$ divides $\fc(v)$. By Lemma~\ref{lem:flag}(c) with $f=1_{(S'^n/8,\,8S'^n)}$, the left side is at most
\[
\sum_{0<\|v\|<R}\ \sum_{\fd\mid\fc(v)}\Nm(\fd)^{-1}\Pr\bigl[\Nm\fd_*>S'^n/(8\Nm\fd)\bigr].
\]
\emph{The tail of $\Nm\fd_*$.} Let $r\ge2$, $y\ge1$ and $\eta=1/(1+\ln y)$. By Markov's inequality, $\Pr[\Nm\fd_*>y]\le y^{\eta-1}\mathbb E\Nm\fd_*^{1-\eta}=y^{\eta-1}\prod_{j=2}^r\zeta_K(j-1+\eta)/\zeta_K(j)\le y^{\eta-1}\zeta_K(1+\eta)\le e(2+\ln y)^N/y$, using $\zeta_K(1+\eta)\le\zeta(1+\eta)^N\le(1+1/\eta)^N$ and $y^\eta\le e$. For $r=1$ the probability is $1[y<1]$.

\emph{$r\ge2$.} Each summand is at most $8e(2+n\ln S')^N/S'^n$; if $S'^n/(8\Nm\fd)<1$, it is at most $\Nm\fd^{-1}<8/S'^n$. The pairs $(v,\fd)$ with $\fd\mid\fc(v)$ are those with $v\in\fd^r$. As $\lambda_1(\fd^r)\ge\Nm(\fd)^{1/N}$ (Section~\ref{sec:prelim}), only ideals with $\Nm\fd<R^N$ contribute, and a packing argument gives $\#\{v\in\fd^r:0<\|v\|<R\}\le(1+2R/\Nm(\fd)^{1/N})^n\le(3R)^n\Nm(\fd)^{-r}$. So the number of pairs is at most $(3R)^n\zeta_K(r)\le(3R)^n\zeta_K(2)\le2(3R)^n$, by \eqref{eq:sq}.

\emph{$r=1$.} Then $n=N$, each summand is at most $8/S'^N$, and the number of pairs is at most $(3R)^N\sum_{\Nm\fd<R^N}\Nm\fd^{-1}\le(3R)^Ne(2+N\ln R)^N$, by Rankin's bound $\sum_{\Nm\fd\le z}\Nm\fd^{-1}\le z^\eta\zeta_K(1+\eta)$ with $\eta=1/(1+\ln z)$. As $R\le S'$, both cases give the claim.
\end{proof}

\begin{lemma}[Gaussian sums on $\HomO(Y,S'^{-1}\cO^r)$]\label{lem:gauss}
Let $S'>0$ and $Y\in\cL$ with $S'\lambda_1(Y)\ge2^{12n}\sqrt N$, and let $\Lambda=\HomO(Y,S'^{-1}\cO^r)$. Then $\det\Lambda\cdot\sum_{U\in\Lambda}\varphi_0(U)\in[1-e^{-3^n},1+e^{-3^n}]$ and $\det\Lambda\cdot\sum_{U\in\Lambda,\,\|U-\Id\|>2^{-5n}}\varphi_0(U)\le2e^{-3^n}$. Every $U$ with $\|U-\Id\|\le2^{-5n}$ satisfies $|\log_2|\det U||\le3n2^{-5n}$.
\end{lemma}

\begin{proof}
As $U^{\mathsf T}\in\Mf$ commutes with $x$, $U\in\Lambda$ if and only if $U^{\mathsf T}e_j\in S'^{-1}Y^*$ for all $j$. By \eqref{eq:frob}, the dual of $\Lambda^{\mathsf T}$ in $\Mf$ is $\{V\in\Mf:Ve_j\in N^{-1}S'Y\text{ for all }j\}$, whose nonzero elements have Frobenius norm at least $S'\lambda_1(Y)/\sqrt N\ge2^{12n}=2^{6n}/\vr_0$; transposition is an isometry. By \cite[Fact~2.3(b)]{ant26p2} with $k'=d\le n^2$, these points have mass at most $e^{-3^n}$ under $\rho_{1/\vr_0}$. Poisson summation \cite[Fact~2.3(a)]{ant26p2} gives the first claim, and \cite[Lemma~13.1(b)]{ant26p2} with $t/s=2^n$ the second. The last claim holds because $|\det U|\in[(1-2^{-5n})^n,(1+2^{-5n})^n]$.
\end{proof}

\begin{lemma}[The cusp]\label{lem:cusp}
$\nu(\{Y:\frac15<\det Y<5,\ \lambda_1(Y)\ge2^{-3n}\})<\infty$ and $\nu(\{Y:\frac15<\det Y<5,\ \lambda_1(Y)<2^{-3n}\})\le2^{-2.5n^2}$.
\end{lemma}

\begin{proof}
Let $\hat\omega(\tau)=\max\{0,1-|\log_2\tau|/3\}$; it is supported in $(\frac18,8)$, at least $0.22$ on $(\frac15,5)$, and Lipschitz with constant $\frac13$ in $\log_2\tau$. Let $\theta_k=2^{-3n}S^{1-k}$ and $S_k=S^{k+1}$, so that $S_k\theta_{k+1}=2^{13n}$; let $A_0=\{\frac15<\det Y<5,\ \lambda_1(Y)\ge\theta_1\}$ and $A_k=\{\frac15<\det Y<5,\ \theta_{k+1}\le\lambda_1(Y)<\theta_k\}$ for $k\ge1$. Apply \eqref{eq:unfold} to $\Gamma=S_k^{-1}\cO^r$ and $F(Y,U)=1_{A_k}(Y)\,\hat\omega(\det UY)\,\varphi_0(U)\,1[\|U-\Id\|\le2^{-5n}]$.

\emph{The right side.} For $Y\in A_k$, Lemma~\ref{lem:gauss} applies with $S'=S_k$, and $\hat\omega(\det UY)\ge0.22-n2^{-5n}$ for the $U$ that contribute; so the right side is at least $0.2\,\nu(A_k)$.

\emph{The left side.} Write $\Gamma'=S_k^{-1}L$; then $\det UY=\det\Gamma'=m/S_k^n$, and $\lambda_1(U^{-1}\Gamma')<\theta_k$ with $\|U-\Id\|\le2^{-5n}$ forces $\lambda_1(L)<1.01\,\theta_kS_k$. As $\int_G\varphi_0(U)\,dU\le1$, the left side is at most $Z_K^{-1}\sum m^{-r}$ over the $L$ with $m/S_k^n\in(\frac18,8)$ and $\lambda_1(L)<1.01\theta_kS_k$ for $k\ge1$, and at most $Z_K^{-1}\sum_{L:\,m/S^n\in(1/8,8)}m^{-r}<\infty$ for $k=0$, by Lemma~\ref{lem:flag}(c).

For $k\ge1$, Lemma~\ref{lem:count} with $R=1.01\theta_kS_k=1.01\cdot2^{-3n}S^2\in[1,S_k]$ gives $\nu(A_k)\le80e\,(2+n(k+1)\ln S)^N(3.03\cdot2^{-3n}S^{1-k})^n$. The term for $k=1$ is at most $80e\,(23n^2)^N3.03^n2^{-3n^2}$, consecutive terms decrease by a factor at least $2$, and $\lambda_1(Y)>0$; so the union over $k\ge1$ has measure at most $160e\,(23n^2)^N3.03^n2^{-3n^2}\le2^{-2.5n^2}$.
\end{proof}

\begin{corollary}[The determinant marginal]\label{cor:marginal}
The image of $\nu$ under $Y\mapsto\det Y$ is $\kappa_\nu\,d\tau/\tau$ for a number $\kappa_\nu\in(0,\infty)$. Hence $c_\nu=\kappa_\nu\ln2=\int\omega(\det Y)\,d\nu(Y)$, and $\mu_\omega=\omega(\det Y)\,d\nu(Y)/c_\nu$ is a probability measure on $\cL$ that is invariant under $Y\mapsto Y^*$.
\end{corollary}

\begin{proof}
The image measure is invariant under $\tau\mapsto t^n\tau$ for all $t>0$, since $\nu$ is invariant under dilations, and it is finite on $(\frac15,5)$ by Lemma~\ref{lem:cusp}; so it is a multiple $\kappa_\nu$ of $d\tau/\tau$, and $\kappa_\nu>0$ by Lemma~\ref{lem:window}. Moreover $\int\omega(\tau)\,d\tau/\tau=\ln2$ and $\omega(1/\tau)=\omega(\tau)$.
\end{proof}

\begin{lemma}[Window masses]\label{lem:window}
Let $S'\ge S$, and let $\varpi:(0,\infty)\to[0,1]$ be supported in $[\frac14,4]$ with $|\varpi(\tau)-\varpi(\tau')|\le|\log_2(\tau/\tau')|$. Then $|c_W^\varpi(S')-\kappa_\nu\int\varpi\,d\tau/\tau|\le2^{-4n}\kappa_\nu$. Moreover $c_W^\omega(S')\ge(4N^2)^{-N}/7$ and $\kappa_\nu\ge(4N^2)^{-N}/6$. In particular, with $\varpi=\omega$ and with the trapezoid $\varpi=\min\{1,\max\{0,2-|\log_2\tau|\}\}\ge1_{(1/2,2)}$,
\begin{equation}\label{eq:cw}
c_W=(1\pm2^{1-4n})\,c_\nu,\qquad\frac1{Z_K}\sum_{L:\ m/S^n\in(1/2,2)}m^{-r}\le3.1\,c_W .
\end{equation}
\end{lemma}

\begin{proof}
Let $\Gamma'_0=S'^{-1}\cO^r$, $G'=\{Y:\frac15<\det Y<5,\ \lambda_1(Y)\ge2^{13n}/S'\}$, and
\[
D^\varpi(Y)=\det\HomO(Y,\Gamma'_0)\sum_U\varpi(\det UY)\,\varphi_0(U),
\]
the sum over the nonsingular $U\in\HomO(Y,\Gamma'_0)$. By \eqref{eq:unfold} with $F(Y,U)=f(Y)\varpi(\det UY)\varphi_0(U)$, for every measurable $f\ge0$ on $\cL$,
\begin{equation}\label{eq:law}
\frac1{Z_K}\sum_Lm^{-r}\varpi(m/S'^n)\,\mathbb E_Tf(T^{-1}S'^{-1}L)=\int f\,D^\varpi\,d\nu,
\end{equation}
where $T$ has density $\varphi_0$ on $\Mf$.

(i) With $f=1$: $c_W^\varpi(S')=\int D^\varpi\,d\nu$.

(ii) With $f=1_{\cL\setminus G'}$: if $\|T-\Id\|\le2^{-5n}$ and $m/S'^n\in[\frac14,4]$, then $\det(T^{-1}S'^{-1}L)\in(\frac15,5)$, and $T^{-1}S'^{-1}L\notin G'$ forces $\lambda_1(L)<1.01\cdot2^{13n}$. By \cite[Lemma~13.1(a)]{ant26p2} the event $\|T-\Id\|>2^{-5n}$ has probability at most $e^{-3^n}$, and by Lemma~\ref{lem:count} with $R=1.01\cdot2^{13n}$,
\[
\int_{\cL\setminus G'}D^\varpi\,d\nu\le e^{-3^n}c_W^\varpi(S')+16e(2+n\ln S')^N(3.03\cdot2^{13n}/S')^n\le e^{-3^n}c_W^\varpi(S')+2^{-2.5n^2},
\]
since $(2+n\ln S')^N/S'^n$ decreases in $S'\ge S$.

(iii) On $G'$, Lemma~\ref{lem:gauss} and the Lipschitz property give $|D^\varpi(Y)-\varpi(\det Y)|\le4n2^{-5n}$; moreover $\nu(G')\le\kappa_\nu\ln25$, and $\int_{G'}\varpi(\det Y)\,d\nu$ differs from $\kappa_\nu\int\varpi\,d\tau/\tau$ by at most $\nu(\{\frac15<\det Y<5,\ \lambda_1(Y)<2^{-3n}\})\le2^{-2.5n^2}$ (Lemma~\ref{lem:cusp}).

Together,
\begin{equation}\label{eq:window}
\Bigl|c_W^\varpi(S')-\kappa_\nu\int\varpi\,\frac{d\tau}\tau\Bigr|\le e^{-3^n}c_W^\varpi(S')+2^{1-2.5n^2}+13n2^{-5n}\kappa_\nu .
\end{equation}

\emph{A lower bound for $c_W^\omega$.} The term $\fd_*=\cO$ of Lemma~\ref{lem:flag}(c), which has probability $Z_K^{-1}$, gives $c_W^\omega(S')\ge Z_K^{-1}\sum_\fd\omega(\Nm\fd/S'^n)/\Nm\fd$. The elements $\alpha=\lceil S'^r\rceil+\beta$, with $\beta\in\cO$ whose coefficients have absolute value at most $S'^r/(4N^2)$, satisfy $|\sigma(\alpha)/S'^r-1|\le1/(4N)+S'^{-r}$ in every complex embedding $\sigma$; so $\Nm(\alpha)/S'^n\in(0.74,1.29)\subset(2^{-1/2},2^{1/2})$ and $\omega(\Nm(\alpha)/S'^n)\ge\frac12$. Two of them generate the same ideal only if their ratio $u$ is a unit with $|\sigma(u)-1|<1$ in every embedding, that is, $|\Nm(u-1)|<1$, which forces $u=1$. There are at least $(S'^r/(4N^2))^N$ of them, and $Z_K\le2.4$ by Lemma~\ref{lem:primes}; so $c_W^\omega(S')\ge(4N^2)^{-N}/(2\cdot1.29\cdot2.4)\ge(4N^2)^{-N}/7$. With \eqref{eq:window} for $\varpi=\omega$ this gives $\kappa_\nu\ge(4N^2)^{-N}/6>0$. Then $2^{1-2.5n^2}\le2^{-2n^2}\kappa_\nu$, and $c_W^\varpi(S')\le3\kappa_\nu$, so \eqref{eq:window} gives the first claim for $n\ge C$. For \eqref{eq:cw}: $\int\omega\,d\tau/\tau=\ln2$, the trapezoid has integral $3\ln2$, and $c_\nu=\kappa_\nu\ln2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:haar}]
The first claim is \cite[Lemma~13.1(a)]{ant26p2} for $s=\vr_0$ and $t=2^{-5n}$, on the subspace $\Mf$. By \eqref{eq:law} with $S'=S$ and $\varpi=\omega$, the law of $Y$ has the density $D=D^\omega/c_W$ with respect to $\nu$. With $G'$ as in the proof of Lemma~\ref{lem:window}, for $S'=S$, the statistical distance is
\begin{align*}
\int\max\Bigl\{0,\frac{\omega(\det Y)}{c_\nu}-D(Y)\Bigr\}d\nu
&\le\int_{G'}\omega(\det Y)\,\Bigl|\frac1{c_\nu}-\frac1{c_W}\Bigr|d\nu+\frac{4n2^{-5n}\nu(G')}{c_W}+\mu_\omega(\cL\setminus G')\\
&\le\frac{|c_W-c_\nu|}{c_W}+19n2^{-5n}+\frac{2^{-2.5n^2}}{c_\nu},
\end{align*}
which is at most $2^{3-4n}$ by \eqref{eq:cw}, Lemma~\ref{lem:cusp} and $c_\nu\ge(4N^2)^{-N}/9$.
\end{proof}

\begin{definition}[Eligible and typical submodules]\label{def:typical}
A submodule $L\subseteq\cO^r$ of finite index $m$ is \emph{eligible} if $\frac12S^n<m<2S^n$ and the LLL-reduced bases that \cite[Fact~2.1(a)]{ant26p2} computes from $\HNF(L)$ and from $\HNF(L)^{-\mathsf T}$ have Gram--Schmidt norms at most $2^nS$ and $2^n/S$, respectively. It is \emph{typical} if $\frac12S^n<m<2S^n$, $\lambda_1(L)\ge t_*S$ and $\lambda_1(L^*)\ge t_*/S$. Let $\cT$ be the set of typical submodules.
\end{definition}

\begin{lemma}[Typical submodules; module form of {\cite[Lemma~13.7]{ant26p2}}]\label{lem:typical}
Every typical $L$ is eligible and satisfies $\lambda_n(L)\le(n/t_*)S$ and $\lambda_n(L^*)\le n/(t_*S)$. Moreover $W(\cT)\ge1-2^{-1.5n}$, and $W(\cT)=1$ if $r=1$.
\end{lemma}

\begin{proof}
Transference \cite[Fact~2.1(e)]{ant26p2} gives the bounds on $\lambda_n$; a Siegel-reduced basis has Gram--Schmidt norms at most $2^{(n-1)/2}\lambda_n$, which is at most $2^nS$, respectively $2^n/S$, as $n/t_*\le2^{n/2}$. If $r=1$, \eqref{eq:rank1} gives $\lambda_1(L)\ge m^{1/N}\ge S/2$ and $\lambda_1(L^*)\ge m^{-1/N}\ge1/(2S)$ for every $L$ in the support of $W$, and $t_*\le\frac12$.

By Lemma~\ref{lem:count} with $S'=S$ and $R=tS$, and by $c_W\ge(4N^2)^{-N}/7$ (Lemma~\ref{lem:window}), $\Pr_W[\lambda_1(L)<tS]\le112e\,((2+11.1n^2)\cdot4N^2)^N(3t)^n\le305\,(48n^4)^N(3t)^n$, which is at most $305\cdot4^{-n}$ for $t=t_*$ and at most $305\cdot0.26^n$ for $t=1.03t_*$, as $(3t_*)^n=4^{-n}(50n^4)^{-N}$. For the dual, let $T$ and $Y$ be as in Theorem~\ref{thm:haar}; then $SL^*=T^{-\mathsf T}Y^*$, so $\lambda_1(SL^*)<t_*$ implies $\lambda_1(Y^*)<1.01t_*$ or $\|T-\Id\|>2^{-5n}$. By Theorem~\ref{thm:haar} and the invariance of $\mu_\omega$ under duality, $\Pr[\lambda_1(Y^*)<1.01t_*]\le\Pr[\lambda_1(Y)<1.01t_*]+2^{4-4n}$, and $\lambda_1(Y)<1.01t_*$ implies $\lambda_1(L)<1.03t_*S$ or $\|T-\Id\|>2^{-5n}$. Summing, $1-W(\cT)\le610\cdot0.26^n+2^{4-4n}+2e^{-3^n}\le2^{-1.5n}$.
\end{proof}

\section{The query procedure}\label{sec:query}

\begin{algorithm}[Query procedure; module form of {\cite[Algorithm~14.1]{ant26p2}}]\label{alg:query}
Parameters: an oracle $\cA$, a number $g>0$, and a test that decides which answers to a query $L$ are valid; each valid answer determines a vector $u\in L^*\setminus\{0\}$ with $\|u\|\le1.01g/\nd(L)$. Input: a basis $B\in\Q^{n\times n}$ of a module lattice $M$, a rational number $s>0$, a number $\sigma\in[s,2^{2n}s]$, and an integer $X\ge2.05(2^{2n+1}s)^n/\det M$. Let $h_0=2^{-12n}s$ and $s_0=2^{-9n}s$. To fail means to stop with $\psi=0$.
\begin{enumerate}
\item \emph{Distortion.} Draw $U_1\in h_0M_r(\cO)$ with probability proportional to $\rho_{\vr\sigma}(U_1-\sigma\Id)$, and let $m_0=|\det U_1|/\det M$. Fail if $\det U_1=0$ or $2.05m_0>X$.
\item \emph{Sparsification.} Run the first stage of $\mathrm{Sparsify}(B,X)$ (Lemma~\ref{lem:sparsify}), which gives ideals $\fd_1,\dots,\fd_r$ and the number $m'=\prod_j\Nm\fd_j$. Fail unless $0.49<m'/m_0<2.05$. Otherwise run the second stage, which gives $M'$ with $[M:M']=m'$.
\item \emph{Randomized rounding.} Let $B'$ be the LLL-reduced basis of $M'$. Fail if $4^n\|\tilde B'\|>s_0S$. Draw $\tilde U\in\Mf$ by drawing, for $j=1,\dots,r$ independently, $\tilde Ue_j$ from the discrete Gaussian of width $s_0$ on $S^{-1}M'$ with center $U_1e_j$. Fail if $\det\tilde U=0$.
\item \emph{The query.} Let $Y=\tilde U^{-1}M'$, a module lattice that contains $S\cO^r$ because $\tilde U(Se_j)\in M'$; let $L=SY^*\subseteq\cO^r$ and $m=[\cO^r:L]$. Fail with probability $1-\omega(m/S^n)$. Fail if $L$ is not eligible.
\item \emph{Oracle call.} Query $\cA$ on $\HNF(L)$. Fail unless the answer is valid. Put $\psi=1$ and return $\bar w=S\tilde Uu\in M'\subseteq M$.
\end{enumerate}
\end{algorithm}

Stopping in step~2 before the second stage does not change the law of a run that passes step~2. If step~5 is reached, then $\tilde U\in\HomO(Y,M)$, $\det Y=S^n/m\in(\frac12,2)$, and the vector $y=Su$ satisfies $y\in Y\setminus\{0\}$, $\|y\|\le1.01g\,\nd(Y)\le1.1g$ and $\bar w=\tilde Uy$. As $\tilde U$ is rational, $Y$ is a rational module lattice and $y\in K^r$. For an eligible $L$ let $p(L)$ be the probability that the answer of $\cA$ to $\HNF(L)$ is valid. The oracle receives only $\HNF(L)$; so, given that step~5 is reached with the query $L$, the pair $(\psi,\psi y)$ is independent of $(U_1,\tilde U)$, and $\psi=1$ with probability $p(L)$.

\begin{theorem}[The joint law of $L$ and $\tilde U$; module form of {\cite[Theorem~14.4]{ant26p2}}]\label{thm:joint}
In a run of Algorithm~\ref{alg:query} on $(B,s,\sigma,X)$, let $L$ be eligible, $Y=SL^*$, $\Gamma=\sigma^{-1}M$, and $U\in\HomO(Y,\Gamma)$ with $\|U-\Id\|\le0.9$. The probability that step~5 is reached with the query $L$ and with $\tilde U=\sigma U$ is
\[
(1+\theta)\cdot\kappa_XZ_Kc_W\cdot W(L)\cdot\det\HomO(Y,\Gamma)\cdot\varphi(U)\qquad\text{with }|\theta|\le2^{-9n}.
\]
\end{theorem}

\begin{proof}
We follow \cite[proof of Theorem~14.4]{ant26p2}. Let $\tilde U=\sigma U$, $M'=\tilde UY$, and $m'=[M:M']=|\det\tilde U|\det Y/\det M$.

\emph{The inequality $4^n\|\tilde B'\|\le s_0S$.} As $L$ is eligible, $\lambda_n(L^*)\le\sqrt n2^n/S$, so $\lambda_n(M')\le\|\tilde U\|S\lambda_n(L^*)\le1.9\sigma\sqrt n2^n$, and $4^n\|\tilde B'\|\le2^{2.5n}\cdot1.9\cdot2^{2n}s\sqrt n2^n\le2^{7n}s=s_0S$. Hence $S^{-1}M'$ has a basis with Gram--Schmidt norms at most $s_0/4^n$, and $\rho_{1/s_0}((S^{-1}M')^*)\le1+e^{-40n^2}$ \cite[(14.5)]{ant26p2}.

\emph{Normalizing constants.} In step~1, $h_0M_r(\cO)$ is $\sqrt Nh_0\Z^d$ up to an isometry, and $\vr\sigma\ge2^{11n}\sqrt Nh_0$, so the normalizing constant is $(\vr\sigma)^d/(h_0^dN^{d/2})$ up to a factor $1\pm e^{-30n^2}$. In step~3 it is $\prod_j\rho_{s_0}(S^{-1}M'-U_1e_j)=((s_0S)^n/(m'\det M))^r$ up to $1\pm e^{-30n^2}$, and by \eqref{eq:frob}, $\prod_j\rho_{s_0}((\tilde U-U_1)e_j)=\rho_{\sqrt Ns_0}(\tilde U-U_1)$.

\emph{Step~2.} If $\Fr{U_1-\tilde U}\le10^{-4}\sigma/n$, then $|\det U_1|/|\det\tilde U|\in[e^{-0.002},e^{0.002}]$, as $\|\tilde U^{-1}\|\le10/\sigma$; so $m'/m_0\in(0.49,2.05)$, $2.05m_0\le2.05e^{0.002}(1.9\sigma)^n/\det M\le X$, and $m'\le X$. By \eqref{eq:sparsify}, step~2 then returns $M'$ with probability exactly $\kappa_Xm'^{-r}$.

\emph{The sum over $U_1$.} The probability in question is therefore, up to a factor $1\pm3e^{-30n^2}$,
\[
\kappa_Xm'^{-r}\,\omega(m/S^n)\,\frac{(m'\det M)^r}{(s_0S)^d}\,\frac{h_0^dN^{d/2}}{(\vr\sigma)^d}\sum_{U_1}\rho_{\vr\sigma}(U_1-\sigma\Id)\,\rho_{\sqrt Ns_0}(\tilde U-U_1),
\]
over the $U_1\in h_0M_r(\cO)$ that pass steps~1 and~2. Completing the square with $r'=(\vr^2+Ns_0^2/\sigma^2)^{1/2}$ and $r''=\vr\sqrt Ns_0/r'$, the summand is $\rho_{r'\sigma}(\tilde U-\sigma\Id)\rho_{r''}(U_1-\bar U)$ with $\bar U=\tilde U-(Ns_0^2/(r'\sigma)^2)(\tilde U-\sigma\Id)$. As $r''\ge2^{3n-1}\sqrt Nh_0$, the sum of $\rho_{r''}(U_1-\bar U)$ over $h_0M_r(\cO)$ is $(r''/(\sqrt Nh_0))^d$ up to $1\pm e^{-4^n}$; the $U_1$ with $\Fr{U_1-\tilde U}>10^{-4}\sigma/n$ have $\Fr{U_1-\bar U}\ge2^{8n}r''$ and contribute a fraction at most $e^{-4^n}$, by \cite[Fact~2.3(b)]{ant26p2}. So the probability is, up to $1\pm2^{-17n}$,
\[
\kappa_X\,\omega(m/S^n)\,\frac{N^{d/2}(\det M)^r}{(r'\sigma S)^d}\,\rho_{r'}(U-\Id).
\]
\emph{Comparison.} By \eqref{eq:dethom},
\[
\det\HomO(Y,\Gamma)=N^{d/2}\bigl(\sigma^{-n}\det M\cdot m/S^n\bigr)^r,
\]
so $\kappa_XZ_Kc_WW(L)\det\HomO(Y,\Gamma)\varphi(U)$ is the last display with $\vr$ in place of $r'$. With $t=\sqrt Ns_0/\sigma\le\sqrt N2^{-9n}$ we have $(\vr/r')^d\ge1-dt^2/\vr^2$ and $\rho_{r'}(U-\Id)/\rho_\vr(U-\Id)\in[1,\exp(\pi nt^2/\vr^4)]$, both within $2^{-16n}$ of $1$.
\end{proof}

\begin{lemma}[Smoothness of $\HomO(Y,M)$]\label{lem:smooth}
Let $Y,M\in\cL$, and suppose that $Y^*$ is $s$-smooth relative to $\varepsilon$. Then $\HomO(Y,M)$, with the Frobenius norm, is $N\lambda_n(M)s$-smooth relative to $\varepsilon$.
\end{lemma}

\begin{proof}
Choose linearly independent $v_1,\dots,v_n\in M$ with $\|v_i\|\le\lambda_n(M)$ and, greedily, $w_1,\dots,w_r$ among them such that $V_j=\sum_{i\le j}\KR w_i$ has dimension $jN$. This is possible: $M=AP$ with $P\subset K^r$ and $A\in G$, and the $\KR$-span of a $K$-linearly independent family of vectors of $K^r$ is free. Let $M_j=M\cap V_j$, let $\pi_j$ be the orthogonal projection onto $\ell_j=V_j\cap V_{j-1}^\perp$, which lies in $\Mf$ as $x$ is orthogonal, and let $I_j=\pi_j(M_j)\cong M_j/M_{j-1}$, a module lattice of rank one in $\ell_j$ that contains $p_j=\pi_j(w_j)\ne0$, with $\|p_j\|\le\lambda_n(M)$. The lattices $\Lambda^{(j)}=\{U\in\Mf:UY\subseteq M_j\}$ are primitive sublattices of $\HomO(Y,M)$, and the quotient $\Lambda^{(j)}/\Lambda^{(j-1)}$ is $\pi_j\Lambda^{(j)}=\HomO(Y,I_j):=\{U\in\Mf:UY\subseteq I_j\}$: the map $U\mapsto\pi_jU$ is the orthogonal projection of $\spn\Lambda^{(j)}$ along $\spn\Lambda^{(j-1)}$, and it is onto $\HomO(Y,I_j)$ because $Y$ is projective. By (Extensions) of \cite[Lemma~3.2]{ant26p2}, it suffices to show that each $\HomO(Y,I_j)$ is $N\lambda_n(M)s$-smooth.

For $u,y\in\R^n$ let $\langle u,y\rangle_K=\sum_{k=0}^{N-1}\langle u,x^{-k}y\rangle x^k\in\KR$. It is $\KR$-linear in $y$, its constant coefficient is $\langle u,y\rangle$, it maps $Y^*\times Y$ into $\cO$, and $\sum_i\|\langle u,e_i\rangle_K\|^2=\|u\|^2$. Put $\Psi(u)=(y\mapsto\langle u,y\rangle_K\,p_j)\in\Mf$. Then $\Psi(Y^*)\subseteq\HomO(Y,I_j)$, and $\Psi$ is injective, since $a\mapsto ap_j$ is injective on $\KR$ ($I_j$ is isomorphic to a fractional ideal and nonzero elements of $K$ are invertible in $\KR$); so $\Psi(Y^*)$ has rank $n=\operatorname{rk}\HomO(Y,I_j)$ and the same span. By \eqref{eq:frob}, $\Fr{\Psi(u)}^2=N\sum_i\|\langle u,e_i\rangle_Kp_j\|^2\le N^2\|p_j\|^2\|u\|^2$, so $\|\Psi\|\le N\lambda_n(M)$. (Linear images) of \cite[Lemma~3.2]{ant26p2}, applied to $\Lambda=Y^*$, $A=\Psi$ and $\Lambda'=\HomO(Y,I_j)$, gives the claim.
\end{proof}

\begin{proposition}[Properties of the query procedure; module form of {\cite[Proposition~14.7(a),(d)]{ant26p2}}]\label{prop:query}
Consider Algorithm~\ref{alg:query} with parameters $\cA$, $g$ and a test, on an input $(B,s,\sigma,X)$. Let $\cE$ be a set of eligible submodules such that $\eta_{10^{-3}}(\HomO(SL^*,M))\le\vr\sigma/\sqrt2$ for all $L\in\cE$; let $\psi_\cE=1$ if $\psi=1$ and the query lies in $\cE$, $\psi_\cE=0$ otherwise, and $f(\sigma)=\Pr[\psi_\cE=1]$.
\begin{itemize}
\item[(a)] $f(\sigma)\ge0.99\,\kappa_XZ_Kc_W\sum_{L\in\cE}W(L)p(L)\ge0.99\,P_Xc_W\sum_{L\in\cE}W(L)p(L)$.
\item[(d)] $\Pr[\psi=1,\ \|\bar w\|>2g\sigma]\le e^{-20n}$, and $\Pr[\psi_\cE=1,\ \bar w\in V']\le0.73f(\sigma)+e^{-20n}$ for every proper linear subspace $V'\subset\R^n$.
\end{itemize}
\end{proposition}

\begin{proof}
(a) As in \cite[p.~67]{ant26p2}: by Theorem~\ref{thm:joint} and the independence above, with $Y=SL^*$ and $\Gamma=\sigma^{-1}M$,
\[
f(\sigma)\ge(1-2^{-9n})\,\kappa_XZ_Kc_W\sum_{L\in\cE}p(L)W(L)\,\det\HomO(Y,\Gamma)\sum_{\|U-\Id\|\le0.9}\varphi(U).
\]
By the hypothesis on $\cE$, the lattice $\vr^{-1}\HomO(Y,\Gamma)=(\vr\sigma)^{-1}\HomO(Y,M)$ has $\rho_{\sqrt2}(\text{dual}\setminus\{0\})\le10^{-3}$; so by \cite[Fact~2.3(a)]{ant26p2} and \cite[Lemma~13.1(b)]{ant26p2}, with $t=0.9$ and $s=\vr$, where $\vartheta\le e^{-100n}$, the product of the determinant and the inner sum is at least $0.998$. The second inequality is $\kappa_XZ_K\ge P_X$.

(d) Let $\cG$ be the event that $\|U_1/\sigma-\Id\|\le0.4$ and, if step~4 is reached, $\Fr{\tilde U-U_1}\le4n\sqrt Ns_0$. Then $\Pr[\cG^c]\le e^{-20n}$: the first part by \cite[Lemma~13.1(b)]{ant26p2}, with $\vartheta\le e^{-22n}$; the second by \cite[Fact~2.3(b)]{ant26p2} for the discrete Gaussian of Frobenius width $\sqrt Ns_0$ on a coset of a lattice of rank $d$, with $t=4n/\sqrt d\ge4$ and $B(4)^d\le e^{-47n}$. On $\cG$, $\|\tilde U/\sigma-\Id\|\le0.5$, so $\|\bar w\|\le1.5\sigma\cdot1.1g\le2g\sigma$.

Condition on the query $L\in\cE$, on $\psi=1$ and on $y$. By Theorem~\ref{thm:joint} and the independence, $U=\tilde U/\sigma$ then takes each value in $\cK^\circ=\{U\in\HomO(Y,\Gamma):\|U-\Id\|\le0.9\}$ with probability proportional to $\varpi(U)$, where $|\varpi/\varphi-1|\le2^{-9n}$. Let $Z=(U-\Id)/\vr$; under $\varphi$ it is a discrete Gaussian of width $1$ on a coset of $\cN=\vr^{-1}\HomO(Y,\Gamma)$, whose span is $\Mf$ and which satisfies $\rho_{\sqrt2}(\cN^*\setminus\{0\})\le10^{-3}$. As $y\in K^r\setminus\{0\}$ has a coordinate that is invertible in $\KR$, the map $U\mapsto Uy$ is onto $\R^n$; so $\{Z\in\Mf:(\Id+\vr Z)y\in V'\}$ is a proper affine subspace of $\Mf$, of probability at most $0.72$ by \cite[Lemma~5.3(c)]{ant26p2}. Passing to $\cK^\circ$, whose complement has probability at most $e^{-50n}$, and to $\varpi$ gives $0.73$. Summing over $L$, $y$, and adding $\Pr[\cG^c]$, gives (d).
\end{proof}

\section{Passage to the dual lattice}\label{sec:dual}

Let $t_0=2^{-5n}$ and $s_1=2^{8n}S$, so that $t_0S^2=2^{3n}s_1$. For a submodule $L\subseteq\cO^r$ of finite index let $\cD_L$ be the law of the matrix $A\in M_r(\cO)$ with $A^{\mathsf T}e_j-S^2e_j\sim D_{L-S^2e_j,s_1}$ for $j=1,\dots,r$, independently; by \eqref{eq:frob} it gives each $A$ with $A^{\mathsf T}e_j\in L$ for all $j$ a probability proportional to $\rho_{\sqrt Ns_1}(A-S^2\Id)$. Let $\chi(A)=1$ if $\Fr{A-S^2\Id}\le t_0S^2$, and $\chi(A)=0$ otherwise.

\begin{lemma}[Module form of {\cite[Lemma~15.1]{ant26p2}}]\label{lem:dual}
\begin{itemize}
\item[(a)] If $A\in M_r(\cO)$ is nonsingular and $A^{\mathsf T}e_j\in L$ for all $j$, then $L'=AL^*$ is a submodule of $\cO^r$ of finite index, $Ae_j\in L'$ for all $j$, $A^{\mathsf T}L'^*=L$, and $\nd(L)\nd(L')=|\det A|^{1/n}$.
\item[(b)] For every function $p$ with values in $[0,1]$ on the submodules of $\cO^r$ of finite index, with the convention $\chi(A)p(AL^*)=0$ if $\chi(A)=0$,
\[
\sum_{L\in\cT}W(L)\,\mathbb E_{A\sim\cD_L}[\chi(A)\,p(AL^*)]\ge\sum_{L'}W(L')p(L')-2^{-1.4n}.
\]
\end{itemize}
\end{lemma}

\begin{proof}
(a) $L^*$ is a module lattice and $A$ is $K$-linear, so $AL^*$ is an $\cO$-module; $AL^*\subseteq\Z^n$ if and only if $A^{\mathsf T}\Z^n\subseteq L$, which holds because $A^{\mathsf T}\in\Mf$ and $A^{\mathsf T}e_j\in L$; $Ae_j\in AL^*$ because $\Z^n\subseteq L^*$; and $A^{\mathsf T}(AL^*)^*=L$ and $\det L'=|\det A|/\det L$.

(b) As printed in \cite[pp.~68--69]{ant26p2}, with the following changes. The matrices $A$ with $A^{\mathsf T}e_j\in L$ for all $j$ form a lattice isometric, up to the factor $\sqrt N$ of \eqref{eq:frob}, to $L^r$. If $\lambda_1(L^*)\ge2^{-n}/S=2^{7n}/s_1$, then $\prod_j\rho_{s_1}(L-S^2e_j)=(s_1^n/m)^r(1\pm e^{-4^n})$, so the factor $m^{-r}$ of $W(L)$ cancels:
\[
Q(L,A):=W(L)\cD_L(A)=\frac{\omega(m/S^n)\,h(A)}{Z_Kc_W(1+\theta_L)},\qquad h(A)=\frac{\rho_{\sqrt Ns_1}(A-S^2\Id)}{s_1^d}=h(A^{\mathsf T}),
\]
with $|\theta_L|\le e^{-4^n}$.
By (a), $(L,A)\mapsto(AL^*,A^{\mathsf T})$ is an involution on the pairs of a submodule of finite index and a nonsingular matrix as in (a). For a good pair, with $L$ typical and $\chi(A)=1$, the singular values of $A$ lie in $[1-t_0,1+t_0]S^2$, $\lambda_1(L'^*)\ge\lambda_1(L)/\|A\|\ge t_*/(2S)\ge2^{-n}/S$, $|\omega(m'/S^n)-\omega(m/S^n)|\le3nt_0$, and $|Q(L,A)-Q(L',A^{\mathsf T})|\le4nt_0h(A)/(Z_Kc_W)$. The sum of $h(A)/(Z_Kc_W)$ over the good pairs is at most $1.01Z_K^{-1}\sum_{L:\,m/S^n\in(1/2,2)}m^{-r}/c_W\le3.2$, by \eqref{eq:cw}. The change of variables of the printed proof then gives the bound with the error $(1-W(\cT))+e^{-3^n}+26nt_0\le2^{-1.4n}$, by Lemma~\ref{lem:typical}.
\end{proof}

\begin{algorithm}[The dual oracle $\cA^\vee$; {\cite[Algorithm~15.2]{ant26p2}}]\label{alg:dual}
Parameter: an oracle $\cA$. Query: $\HNF(L)$ for an eligible $L$. Draw $A\sim\cD_L$, using the LLL-reduced basis of $L$, whose Gram--Schmidt norms are at most $2^nS\le s_1/\sqrt{\ln(2n+4)/\pi}$. If $\chi(A)=0$, answer $\perp$. Otherwise query $\cA$ on $\HNF(AL^*)$, and answer with $A$ and the answer of $\cA$.
\end{algorithm}

\begin{corollary}[{\cite[Corollary~15.3]{ant26p2}}]\label{cor:dual}
\begin{itemize}
\item[(a)] For every submodule $L'$ of finite index let $\cX(L')$ be a set of answers, let $p(L')$ be the probability that $\cA$ answers $\HNF(L')$ with an element of $\cX(L')$, and for an eligible $L$ let $p^\vee(L)$ be the probability that $\cA^\vee$ answers $\HNF(L)$ with a matrix $A$ and an element of $\cX(AL^*)$. Then $\sum_{L\in\cT}W(L)p^\vee(L)\ge\sum_{L'}W(L')p(L')-2^{-1.4n}$.
\item[(b)] If $A$ is the matrix in an answer other than $\perp$ to $\HNF(L)$, $L'=AL^*$, $u'\in L'\setminus\{0\}$ and $\|u'\|\le g\,\nd(L')$, then $A^{-1}u'\in L^*\setminus\{0\}$ and $\|A^{-1}u'\|\le1.01g/\nd(L)$.
\end{itemize}
\end{corollary}

\begin{proof}
(a) is Lemma~\ref{lem:dual}(b). (b) The numbers $\|A\|$, $1/\|A^{-1}\|$ and $|\det A|^{1/n}=\nd(L)\nd(L')$ lie in $[1-t_0,1+t_0]S^2$.
\end{proof}

\section{The reduction}\label{sec:reduction}

\begin{lemma}[The acceptance probability]\label{lem:accept}
For every integer $X\ge16$,
\[
\pi_*:=P_Xc_W\ \ge\ \underline\pi:=\frac1{4400\,N^{3.05}\ln(2N)\ln^2X}.
\]
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:mertens}, $P_X\ge1/(12N^{2.05}\ln^2X)$, and by \eqref{eq:cw}, $c_W\ge0.69\kappa_\nu$.

\emph{$\kappa_\nu\ge0.99\rho_K$.} By Lemma~\ref{lem:window}, $|c_W^\omega(S')-\kappa_\nu\ln2|\le2^{-4n}\kappa_\nu$ for all $S'\ge S$. By Lemma~\ref{lem:flag}(c), $c_W^\omega(S')=\mathbb E\,\Phi(S'^n/\Nm\fd_*)$ with $\Phi(y)=\sum_\fd\omega(\Nm\fd/y)/\Nm\fd$. By the ideal theorem, $\#\{\fd:\Nm\fd\le z\}=\rho_Kz+o(z)$ (see \cite[Chapter~VI]{lan94}), and partial summation, $\Phi$ is bounded and $\Phi(y)\to\rho_K\ln2$ as $y\to\infty$; by dominated convergence $c_W^\omega(S')\to\rho_K\ln2$ as $S'\to\infty$. Hence $|\rho_K-\kappa_\nu|\ln2\le2^{-4n}\kappa_\nu$.

\emph{The residue.} By Lemma~\ref{lem:residue}, $\rho_K\ge1/(250N\ln(2N))$ for $N\ge4$, and $\rho_K\in\{1,\pi/4\}$ for $N\in\{1,2\}$. So $\pi_*\ge0.683\rho_K/(12N^{2.05}\ln^2X)$, which is at least $1/(4400N^{3.05}\ln(2N)\ln^2X)$ for $N\ge4$ and at least $0.044/(N^{2.05}\ln^2X)$ for $N\le2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
\emph{The algorithm.} Replace $B$ by an LLL-reduced basis $b_1,\dots,b_n$ of $M$. Let $\sigma_0$ be a rational number in $[1,2]\cdot(15nN/t_*)\max_i\|b_i\|$, let $\sigma_j=2^{-j}\sigma_0$ for $j=0,\dots,n$, and let $X$ be the largest of the integers $\lceil2.05(2^{2n+1}\sigma_j)^n/\det M\rceil$; as $\det M\le\max_i\|b_i\|^n$, $X\ge16$. If $\ln X>e^n$, solve SIVP on $M$ exactly in time $2^{O(n)}$ times a polynomial in the bit length of $B$ \cite{mv10}, as in \cite[p.~55]{ant26p2}, and stop; in this case the bit length of $B$ is at least $e^n$ divided by a polynomial in $n$, so this takes polynomial time. Otherwise let $J$ be an integer, computed from $n$, $N$, $X$ and $\delta$, with $40n/(\delta\underline\pi)\le J\le80n/(\delta\underline\pi)+1$. For each $j$, run the following $J$ times: draw a uniform bit $b$ and run Algorithm~\ref{alg:query} on $(B,\sigma_j,\sigma_j,X)$ with the number $g$ and
\begin{itemize}
\item if $b=0$: the oracle $\cA$, whose valid answers to a query $L$ are the solutions in $L^*$, that is, a vector $u\in L^*\setminus\{0\}$ with $\|u\|\le g/\nd(L)$ and the bit for the dual;
\item if $b=1$: the oracle $\cA^\vee$, whose valid answers consist of a matrix $A$ and a solution in $AL^*$ for the query $AL^*$, with vector $u'$; such an answer determines $u=A^{-1}u'$ (Corollary~\ref{cor:dual}(b)).
\end{itemize}
For each $j$ build a list: starting with the empty list, append $\bar w$ whenever $\psi=1$, $\|\bar w\|\le2g\sigma_j$ and $\bar w$ is not in the span of the list. Among the lists with $n$ elements output one whose largest norm is minimal, and output $B$ if there is none.

\emph{The scale.} Let $\sigma_*=15nN\lambda_n(M)/t_*$. As $\lambda_n(M)\le\max_i\|b_i\|\le2^{(n-1)/2}\lambda_n(M)$, there is a $j$ with $\sigma_*\le\sigma_j\le2\sigma_*$; fix it.

\emph{Smoothness.} For a typical $L$ the lattice $Y=SL^*$ has $\lambda_1(Y)\ge t_*$, so $\eta_{2^{-n}}(Y^*)\le\sqrt n/t_*$ by \cite[Lemma~3.2]{mr07}, and $Y^*$ is $(\sqrt n/t_*)$-smooth relative to $2^{-n}$ by \cite[Lemma~3.2(e)]{ant26p2}. By Lemma~\ref{lem:smooth}, $\HomO(Y,M)$ is $s'$-smooth relative to $2^{-n}$, with $s'=N\lambda_n(M)\sqrt n/t_*$. Its rank is $d\le n^2$, and $(1+2^{-n})^d-1\le10^{-3}$. As $\vr\sigma_j\ge\vr\sigma_*=1.5\sqrt nN\lambda_n(M)/t_*\ge\sqrt2s'$, \cite[Corollary~5.4(a)]{ant26p2} with $\mu=1$ gives $\eta_{10^{-3}}(\HomO(Y,M))\le\vr\sigma_j/\sqrt2$. So Proposition~\ref{prop:query} applies with $\cE=\cT$, for $b=0$ and for $b=1$.

\emph{Success.} If an answer of $\cA$ to $L$ solves $\HSVP^\pm_g$, it is a solution in $L$ or in $L^*$. By Corollary~\ref{cor:dual}(a), with $\cX(L')$ the set of solutions in $L'$, and by Lemma~\ref{lem:typical}, the sums $\sum_{L\in\cT}W(L)p(L)$ for $b=0$ and $b=1$ add up to at least $\delta-2^{1-1.4n}\ge0.99\delta$. By Proposition~\ref{prop:query}(a), the mean of $f(\sigma_j)$ over $b$ is at least $0.49\pi_*\delta$. By Proposition~\ref{prop:query}(d), for every proper subspace $V'$, a run returns $\psi=1$ and a vector $\bar w\notin V'$ with $\|\bar w\|\le2g\sigma_j$ with probability at least $0.27\cdot0.49\pi_*\delta-2e^{-20n}\ge0.1\pi_*\delta$; here $\pi_*\delta\ge e^{-3n}$, by Lemma~\ref{lem:accept}, $\ln X\le e^n$ and $\delta\ge2^{-n/2}$. As long as the list for this $j$ does not span $\R^n$, each further run therefore appends a vector with probability at least $0.1\pi_*\delta\ge0.1\underline\pi\delta$, whatever happened before; by the Chernoff bound, as $J\ge40n/(\delta\underline\pi)$, the list has $n$ elements at the end except with probability $2^{-n-1}$. Its vectors are linearly independent vectors of $M$ of norm at most $2g\sigma_j\le4g\sigma_*=60(nN/t_*)g\lambda_n(M)=\gamma\lambda_n(M)$, and so are those of the output list.

\emph{The constant.} $\gamma=60nN\cdot12(50n^4)^{1/r}g=720nN(50n^4)^{1/r}g$. As $N\le n$ and $(50n^4)^{1/r}\le50n^4$, $\gamma\le36000n^6g$; and if $r\ge6+4\log_2n$, then $(50n^4)^{1/r}\le2$.

\emph{Queries and running time.} Each run makes at most one query, to $\cA$ or through $\cA^\vee$, and the queries do not depend on the answers. There are $(n+1)J=O(n^2N^{3.05}\ln(2N)\ln^2X/\delta)$ runs, and $\ln X$ is bounded by a polynomial in $n$ and the bit length of $B$. Each run takes expected polynomial time (Lemma~\ref{lem:sparsify}, \cite[Fact~2.3(e)]{ant26p2}, and the Hermite normal form and LLL algorithms); answers are read only up to a bound on the bit length of valid answers, as in \cite[Appendix~A.3]{ant26p2}.
\end{proof}

\begin{remark}[Where the residue enters]\label{rem:residue}
Lemma~\ref{lem:accept}, and hence Lemma~\ref{lem:residue} and Stark's lemma, are used only for the choice of $J$ and for the inequality $\pi_*\delta\ge e^{-3n}$, which absorbs the terms $e^{-20n}$ of Proposition~\ref{prop:query}(d). The correctness of the query law (Theorem~\ref{thm:joint}), the comparison with the invariant measure (Theorem~\ref{thm:haar}) and the approximation factor do not use them.
\end{remark}

\begin{proof}[Proof of Corollary~\ref{cor:rank1}]
For $r=1$ we have $n=N$, $Z_K=1$, and $(50n^4)^{1/r}=50N^4$, so $\gamma=720\cdot N\cdot N\cdot50N^4g=36000N^6g$. Module lattices of rank one with a rational basis are the nonzero fractional ideals of $\cO$; the submodules of $\cO$ of finite index are the nonzero ideals, with $[\cO:\fa]=\Nm\fa=\det\fa$, so $W_{\cO,1}$ is as stated and $\nd(\fa)=\Nm(\fa)^{1/N}$. Theorem~\ref{thm:main} gives $N$ linearly independent vectors of $M$ of norm at most $\gamma\lambda_N(M)=\gamma\lambda_1(M)$ (Section~\ref{sec:prelim}); output the shortest. The second claim is Theorem~\ref{thm:haar} for $r=1$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:sivp}]
By Lemma~\ref{lem:typical}, every vector of a solution of $\SIVP_{\gamma'}$ for a typical $L$ has norm at most $\gamma'(n/t_*)S\le1.1\gamma'(n/t_*)\nd(L)$, as $\nd(L)\ge2^{-1/n}S$. So, for a rational $g$ with $1.1\gamma'n/t_*\le g\le1.11\gamma'n/t_*$, the first vector of an answer, with the bit for the primal lattice, solves $\HSVP^\pm_g$ with probability at least $\delta-2^{-1.5n}\ge\delta/2\ge2^{-n/2}$. Theorem~\ref{thm:main} with $\delta/2$ gives the factor $720nN(50n^4)^{1/r}\cdot1.11\cdot12n(50n^4)^{1/r}\gamma'\le9600n^2N(50n^4)^{2/r}\gamma'$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:haar}]
Let $\cA$ answer $\HNF(L)$ with the answer of $\cA_0$ to $S^{-1}\HNF(L)$, with its vector multiplied by $S$ if the bit specifies $S^{-1}L$ and by $S^{-1}$ if it specifies $SL^*$; a solution of $\HSVP^\pm_g$ for $S^{-1}L$ becomes one for $L$. Let $(L,T,Y)$ be as in Theorem~\ref{thm:haar}, so that $S^{-1}\HNF(L)$ is a rational basis of $TY$. Let $Y'\sim\mu_\omega$ and, given $Y'=Y_0$, let $(T',L')$ have the conditional law of $(T,L)$ given $Y=Y_0$. The law of $(Y',T',L')$ is within statistical distance $2^{3-4n}$ of that of $(Y,T,L)$; so $S^{-1}\HNF(L')$ is a basis of $T'Y'$ and $\|T'-\Id\|\le2^{-5n}$, except with probability $2^{3-4n}+e^{-3^n}$. In the exceptional case replace $(T',S^{-1}\HNF(L'))$ by a pair $(T'',\Theta'')$ that is a measurable function of $Y'$, with $T''\in G$, $\|T''-\Id\|\le2^{-5n}$ and $\Theta''$ a rational basis of $T''Y'$. It exists: write $Y'=AP$ measurably, with $P$ in a fixed finite set of rational representatives of the orbits and $A\in G$; let $A'$ be the first element, in a fixed enumeration of $M_r(K)$, with $\|A'A^{-1}-\Id\|\le2^{-5n}$, which exists because $K$ is dense in $\KR$; and put $T''=A'A^{-1}$ and $\Theta''=A'B_P$ for a fixed rational basis $B_P$ of $P$. The resulting random variables satisfy the hypothesis of Corollary~\ref{cor:haar}, so $\cA$ solves $\HSVP^\pm_g$ on $W$ with probability at least $\delta-2^{5-4n}\ge\delta/2\ge2^{-n/2}$. Apply Theorem~\ref{thm:main} with $\delta/2$; each query of $\cA$ is one query $S^{-1}\HNF(L)$ to $\cA_0$, a rational matrix of bit length polynomial in $n$.
\end{proof}

\begin{remark}[Sampling $W_{\cO,r}$]\label{rem:sampleW}
$\mathrm{Sparsify}$ applied to the standard basis of $\cO^r$ with $X=2S^n$, followed by acceptance with probability $\omega(m/S^n)$, returns, by \eqref{eq:sparsify}, a submodule $L$ with law $W$ on acceptance, and accepts with probability $\kappa_XZ_Kc_W\ge P_Xc_W\ge\underline\pi$. As $\ln X\le12n^2$, this takes expected time polynomial in $n$. The first stage alone decides acceptance, so the second stage is run only once.
\end{remark}

\section{A lower bound for the residue of \texorpdfstring{$\zeta_K$}{the Dedekind zeta function}}\label{sec:residue}

\begin{lemma}\label{lem:residue}
Let $N\ge4$ be a power of two and $K=\Q(\zeta_{2N})$. Then $\rho_K\ge1/(250N\ln N)$.
\end{lemma}

The proof uses three standard facts. First, $K$ is totally complex of degree $N$, so $r_1=0$ and $r_2=N/2$, and its discriminant has absolute value $d_K=N^N$ \cite[Proposition~2.1]{was97}; put $\mathsf L=\ln d_K=N\ln N\ge5.5$. Second, $\zeta_K(s)=\prod_\chi L(s,\chi^*)$, the product over the Dirichlet characters $\chi$ modulo $2N$ of the $L$-functions of the primitive characters $\chi^*$ that induce them \cite[Theorem~4.3]{was97}. Third, the Hadamard product of the completed zeta function $\xi_K(s)=s(s-1)d_K^{s/2}\Gamma_{\C}(s)^{r_2}\zeta_K(s)$, with $\Gamma_\C(s)=2(2\pi)^{-s}\Gamma(s)$, which is entire of order one and satisfies $\xi_K(1-s)=\xi_K(s)$, gives, exactly as for the Riemann zeta function \cite[Chapter~12]{dav00}, the identity
\begin{equation}\label{eq:explicit}
\sum_\rho\operatorname{Re}\frac1{\sigma-\rho}=\frac1\sigma+\frac1{\sigma-1}+\frac{\mathsf L}2+r_2\frac{\Gamma_\C'}{\Gamma_\C}(\sigma)+\frac{\zeta_K'}{\zeta_K}(\sigma)\qquad(\sigma>1),
\end{equation}
where $\rho=\beta+i\tilde\gamma$ runs over the zeros of $\zeta_K$ with $0<\beta<1$, with multiplicity, and the sum converges absolutely; this identity is the starting point of \cite{sta74}. We use Stark's lemma \cite[Lemma~3]{sta74}: \emph{$\zeta_K$ has at most one zero in the region $1-(4\mathsf L)^{-1}\le\operatorname{Re}s<1$, $|\operatorname{Im}s|\le(4\mathsf L)^{-1}$; if it exists, it is real and simple.}

\begin{proof}
\emph{No zero in Stark's box.} A zero of $\zeta_K$ in the box is real and simple, so it is a zero $\beta\in(0,1)$ of exactly one factor $L(s,\chi^*)$, of order one. If $\chi$ is not real, then $L(\beta,\bar\chi^*)=\overline{L(\beta,\chi^*)}=0$ as well, and $\beta$ is a multiple zero of $\zeta_K$. The real characters modulo $2N$ are the trivial one and those of conductors $4$, $8$, $8$. Their $L$-functions do not vanish on $(0,1)$: $\zeta(s)=(1-2^{1-s})^{-1}\sum_{k\ge1}(-1)^{k-1}k^{-s}$ is negative there; and for $0<s<1$ the series $1-3^{-s}+5^{-s}-\cdots$, $\sum_{k\ge0}[f(8k+1)-f(8k+5)]$ with the decreasing function $f(v)=v^{-s}-(v+2)^{-s}$, and $\sum_{k\ge0}[(8k+1)^{-s}+(8k+3)^{-s}-(8k+5)^{-s}-(8k+7)^{-s}]$ are positive, being sums of positive groups of terms. So $\zeta_K$ has no zero in the box.

\emph{Comparison of zeros.} Let $a=\frac1{10}$, $\sigma_1=1+a/\mathsf L$ and $1\le\sigma\le\sigma_1$. For a zero $\rho=\beta+i\tilde\gamma$ put $u=\sigma-\beta>0$ and $u_1=\sigma_1-\beta\ge u$, so that $\operatorname{Re}\frac1{\sigma-\rho}=\frac u{u^2+\tilde\gamma^2}$, and let $R=\operatorname{Re}\frac1{\sigma-\rho}/\operatorname{Re}\frac1{\sigma_1-\rho}=\frac u{u_1}\cdot\frac{u_1^2+\tilde\gamma^2}{u^2+\tilde\gamma^2}$. Always $R\le u_1/u$, because $u^2\tilde\gamma^2\le u_1^2\tilde\gamma^2$, and $R\le(u_1^2+\tilde\gamma^2)/(u^2+\tilde\gamma^2)\le1+u_1^2/\tilde\gamma^2$. If $\beta<1-1/(4\mathsf L)$, then $u>1/(4\mathsf L)$ and $u_1-u\le a/\mathsf L$, so $R\le1+4a$. Otherwise $|\tilde\gamma|>1/(4\mathsf L)$, as the box is empty, and $u_1\le(a+\frac14)/\mathsf L$, so $R\le1+16(a+\frac14)^2$. In both cases $R\le K_a:=1+16(a+\frac14)^2=2.96$.

\emph{Integration.} For $1<\sigma\le2$ the term $r_2\Gamma_\C'/\Gamma_\C(\sigma)=r_2(\psi(\sigma)-\ln2\pi)$ is negative, as $\psi(2)=1-\gamma_E<\ln2\pi$, and $\zeta_K'/\zeta_K(\sigma)<0$; so \eqref{eq:explicit} gives $\sum_\rho\operatorname{Re}\frac1{\sigma_1-\rho}\le1+\mathsf L/a+\mathsf L/2$. Let $F(\sigma)=(\sigma-1)\zeta_K(\sigma)$, which is positive on $(1,\sigma_1]$ and extends continuously to $F(1)=\rho_K$. By \eqref{eq:explicit}, for $1<\sigma\le\sigma_1$,
\[
\frac{F'}F(\sigma)=\sum_\rho\operatorname{Re}\frac1{\sigma-\rho}-\frac1\sigma-\frac{\mathsf L}2+r_2(\ln2\pi-\psi(\sigma))\le K_a\sum_\rho\operatorname{Re}\frac1{\sigma_1-\rho}-\frac{\mathsf L}2+2.42\,r_2,
\]
as $\psi(\sigma)\ge\psi(1)=-\gamma_E$ and $\ln2\pi+\gamma_E<2.42$. Integrating over $(1,\sigma_1]$, an interval of length $a/\mathsf L$, and using $F(\sigma_1)\ge\sigma_1-1=a/\mathsf L$ (as $\zeta_K(\sigma_1)\ge1$),
\[
\ln\rho_K\ge\ln\frac a{\mathsf L}-K_a\Bigl(1+\frac a2+\frac a{\mathsf L}\Bigr)+\frac a2-\frac{1.21\,a}{\ln N}.
\]
With $a=\frac1{10}$, $\mathsf L\ge5.5$ and $\ln N\ge1.38$, the right side is at least $-\ln(10\mathsf L)-3.2$, and $10e^{3.2}<250$.
\end{proof}

For $N\in\{1,2\}$, $\rho_K\in\{1,\pi/4\}$, so $\rho_K\ge1/(250N\ln(2N))$ for every power of two $N$. The only input to Lemma~\ref{lem:residue} beyond the classical facts listed before it is Stark's lemma, which we use as stated in \cite[Lemma~3]{sta74}.

\section{Open questions}\label{sec:open}

\begin{enumerate}
\item \emph{The polynomial loss.} The factor $(50n^4)^{1/r}$ in $t_*$ comes from the crude count of Lemma~\ref{lem:count}, which replaces Siegel's mean value theorem. With a mean value theorem of Siegel--Weil type for module lattices (Weil \cite{wei46}; for lattices that are modules over the ring of integers of a number field, the moments computed by Gargava, Serban and Viazovska \cite{gsv23}) one expects $t_*$ of order $\sqrt n$ and a factor $C\cdot N\sqrt n\cdot g$ in Theorem~\ref{thm:main}; we have not carried this out. The width $\vr=1/(10\sqrt n)$ of the distortion is that of \cite{ant26p2}; a width adapted to $\KR$-linear Gaussian matrices may save a further factor $\sqrt N$, which we have not examined.
\item \emph{Rank one.} In rank one every lattice in the support of $W_{\cO,1}$ satisfies the typicality condition with $t_*=\frac12$ in place of $1/(600N^4)$ (Lemma~\ref{lem:typical}), and the uses of $t_*$ in the proof suggest the factor $120N^2g$ in Corollary~\ref{cor:rank1}; we have not verified this variant in full and do not claim it. Whether an ERH-free reduction can reach the loss $\tilde O(\sqrt N)$ of \cite{bdpmw20} is open; the present method needs randomizing ideals of norm $(\mathrm{poly}\,N)^N$, whereas equidistribution at polynomial norm is the kind of statement for which ERH is used.
\item \emph{Other number fields.} The proof uses $\cO=\Z[x]/(x^N+1)$ through the orthogonality of multiplication by $x$ in coefficient coordinates, the explicit prime ideals of Lemma~\ref{lem:primes}, the counts in Lemma~\ref{lem:mertens}, and the absence of real zeros in Section~\ref{sec:residue}. Other number fields, in particular other cyclotomic fields, are not treated.
\item \emph{Short vectors.} Module forms of \cite[Theorem~B(b),(c)]{ant26p2} and of \cite[Theorem~17.2]{ant26p2}, with oracles that return primal--dual pairs and with small widths $\sigma$, would need \cite[Proposition~14.7(b),(c)]{ant26p2} over $\Mf$, and would give, in the same rank, reductions from approximate search SVP on module lattices to SIVP on module lattices and to Hermite-SVP on $W_{\cO,r}$. They are open, as are the module form of \cite[Appendix~A.3]{ant26p2} written out in full and the extension to stateful oracles.
\end{enumerate}

\paragraph{Credits and scope.} The architecture of the reduction, the unfolding identity and every estimate quoted from \cite{ant26p2} are those of paper~2 of Anthropic's formal-mathematics release, whose results were found by an AI model and whose main statements are formalized in Lean. The rank-one randomization by a random ideal and a Gaussian cofactor, and the generation of random factored ideals by Kalai's algorithm adapted to prime ideals, are Gentry's \cite{gen09,gen10}, after Kalai \cite{kal03}. The statements are asymptotic, with constants that are not optimized, and say nothing about concrete parameters.

\end{document}